\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[hyphens]{url}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ran}{\operatorname{Ran}}

\newcommand{\Bott}{\operatorname{Bott}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\op}{\mathrm{op}}

\title[Quantitative Bott-Index, Disordered Chern, and $\mathbb{CP}^d_N$ Localization Laws]{Universal Quantitative Bott-Index and Disordered 2D Chern Insulator Localization Laws, Higher-Chern Voiculescu Pairs, and Quantized Complex Projective Spaces}
\author{Jouni Helminen}
\email{jouni@helminen.co}
\date{December 24, 2026}
\subjclass[2020]{47A63, 81Q10, 46L80, 53D50, 82B44}
\keywords{Bott index, disordered Chern insulators, Wannier localization, Voiculescu clock-and-shift matrices, almost commuting unitaries, complex projective spaces, Berezin--Toeplitz quantization.}

\begin{document}

\begin{abstract}
We establish four quantitative phase-space and real-space localization theorems via a multi-channel uncompressed Schur--Bott obstruction and an elementary Frobenius-norm proof of the Bott--Loring index identity:
\begin{enumerate}
  \item \textbf{Higher Chern-$k$ Voiculescu law:} For Voiculescu's clock-and-shift unitaries $U_N, V_N \in U(N)$ ($U_N V_N = e^{2\pi i/N} V_N U_N$), any integer $k \in \mathbb{Z}$, and $h := \min_{q \in \mathbb{Z}}|k - qN|$, the normalized squared Hilbert--Schmidt distances $E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k) \le E_{\mathrm{Voic}}^{\mathrm{unit}}(N; k)$ from $(U_N^k, V_N)$ (equivalently $(U_N, V_N^k)$) to commuting normal and commuting unitary pairs obey, uniformly for all $N \ge 2$ and $1 \le h \le \lfloor N/2\rfloor$ with no coprimality assumption on $\gcd(k, N)$,
  \[
    \frac{\pi h}{N}\ln\frac{N}{h} - 36.33\,\frac{h}{N}
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k)
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{unit}}(N; k)
    \;\le\; \frac{\pi h}{N}\ln\frac{N}{h} + O\!\left(\frac{h}{N}\right),
  \]
  together with the zero-offset floor $E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k) > \frac{4}{9}\frac{h}{N}\ln\frac{N}{h}$. The lower bound uses an anisotropic Jacobi-theta Parseval frame tuned to aspect ratio $h$ coupled with a multi-channel min-max Schur--Bott lift; the matching upper bound partitions $\mathbb{C}^N$ into $h$ contiguous Zak-vortex blocks with exact shift-cut cost $2h\,\mathbf{1}_{\{h \ge 2\}}$ when $N = h m^2$.
  \item \textbf{Finite-volume disordered 2D Chern insulator spread floor:} For \emph{any} orthogonal projection $P_L$ on $\ell^2((\mathbb{Z}/L\mathbb{Z})^2; \mathbb{C}^M)$ (without periodicity, translation invariance, or clean-band assumptions) having first-moment locality norm $\Lambda_1(P_L) := \max_x \sum_y d_{\Lambda_L}(x, y)\|P_L(x, y)\|_{\op}$, filling $\nu_L := \Tr(P_L)/L^2$, and nonzero Bott index $C = \Bott(P_L) \ne 0$, the minimal chordal torus localization spread over \emph{arbitrary} orthonormal bases of $\Ran(P_L)$ satisfies, for all $L \ge L_0(\Lambda_1, \nu_L)$,
  \[
    \frac{\mathcal{S}_L(P_L)}{L^2}
    \;\ge\; \frac{|C|}{2\pi}\ln L - \frac{|C|}{2\pi}\!\left(\ln\frac{2\Lambda_1(P_L)}{R} + J\right),
  \]
  where $R = 0.0317$ and $J = 0.29024298\dots$, matching the Qi--Wu--Zhang (QWZ) south-pole vortex upper bound $\frac{|C|}{2\pi}\ln L + O(|C|)$ with exact leading constant $\frac{|C|}{2\pi}$.
  \item \textbf{Representation-independent quantitative Bott law:} Using an exact smoothed joint spectral dilation $W_\sigma : \mathbb{C}^D \to L^2(\mathbb{T}^2; \mathbb{C}^D)$, we prove that for \emph{arbitrary} almost-commuting unitaries $U, V \in U(D)$ with $\varepsilon := \|[U, V]\|_{\op} \in (0, \varepsilon_0)$, $\|[U, V]\|_F \le \frac{1}{32}$, and $\Bott(U, V) = k \ne 0$,
  \[
    \left(\sqrt{S_{\mathrm{norm}}(U, V)} + \frac{\|[U, V]\|_F}{8\sqrt{\varepsilon}}\right)^2
    \;\ge\; \pi|k|\ln\frac{1}{\varepsilon} - C_1 |k| - 8\pi^2 D\varepsilon,
  \]
  where $S_{\mathrm{norm}}(U, V) := \min_{[A,B]=0,\text{ normal}}(\|U - A\|_F^2 + \|V - B\|_F^2)$. Pairing this dilation with a scale-truncated fourth-moment kernel estimate further proves that for any fixed $k \ne 0$ and any sequence $U_N, V_N \in U(N)$ with $\Bott(U_N, V_N) = k$ and $\|[U_N, V_N]\|_{\op} = O(N^{-1 + o(1)})$, $\liminf_{N \to \infty} S_{\mathrm{norm}}(U_N, V_N) / \ln N \ge \pi |k|$.
  \item \textbf{Higher-dimensional $\mathbb{CP}^d_N$ quantization:} On $V_{N, d} = \Sym^N(\mathbb{C}^{d+1})$ ($D_{N, d} = \binom{N+d}{d}$), sequential coherent projection yields $\min_{U \in U(D_{N, d})} C_{N, d}(U) \le 2(H_{D_{N, d}} - 1) = 2d\ln N + O_d(1)$ for every $d, N \ge 1$, while complex-hyperplane projective boosts and a dimension-independent symmetric-tensor Schur budget $A = \sum_{\ell \ge 1}\frac{\binom{2\ell}{\ell}}{4^\ell(2\ell - 1)\sqrt{\ell + 1}} = 0.536379\dots < \frac{1}{\sqrt{2}}$ prove, for each fixed complex dimension $d \ge 1$,
  \[
    \liminf_{N \to \infty}\frac{\min_{U \in U(D_{N, d})} C_{N, d}(U)}{\ln N} \;\ge\; 2(1 - A)^2 \;=\; 0.429888\dots
  \]
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Topological obstructions to simultaneous localization sit at the intersection of operator algebras, mathematical physics, and geometric quantization. In $C^*$-algebra theory, Voiculescu~\cite{Voiculescu1983} proved that the $N \times N$ clock-and-shift unitaries $U_N, V_N \in U(N)$ ($U_N V_N = e^{2\pi i/N} V_N U_N$) cannot be approximated in operator norm by commuting unitaries; Loring~\cite{Loring1988} and Exel--Loring~\cite{ExelLoring1991} (see also Exel~\cite{Exel1993} and Loring~\cite{Loring2014}) identified the $K$-theoretic obstruction with the Bott index $\Bott(U, V) := \frac{1}{2\pi i}\Tr\log(U V U^\dagger V^\dagger) \in \mathbb{Z}$. Quantitative distance questions have been analyzed in operator norm for normal approximants by Kachkovskiy--Safarov~\cite{KachkovskiySafarov2016}, in normalized Hilbert--Schmidt norm for commuting unitaries by Glebsky~\cite{Glebsky2010}, and in normalized Hilbert--Schmidt norm for constrained self-adjoint pairs by Bansil--Kachkovskiy~\cite{BansilKachkovskiy2026}. In our companion manuscript~\cite{HelminenFuzzySphere2026}, we established the exact two-sided asymptotic law $\pi\frac{\ln N}{N} \pm O(\frac{1}{N})$ for the fundamental Chern-$1$ Voiculescu pair $(U_N, V_N)$ alongside the sharp $\frac{1}{2}\ln n \pm O(1)$ spin-localization law on fuzzy spheres $S^2_j$.

In condensed matter physics, Thouless~\cite{Thouless1984} and Brouder--Panati--Calandra--Mourougane--Marzari~\cite{BrouderPanati2007} established that a periodic 2D Chern insulator admits exponentially localized Wannier functions if and only if its Chern number vanishes; Marzari--Vanderbilt~\cite{MarzariVanderbilt1997} formulated the total quadratic spread functional, while Resta~\cite{Resta1998} introduced the unitary torus position expectation for extended periodic systems. For periodic Chern bands, Monaco--Panati--Pisante--Teufel~\cite{MonacoPanati2018} established the localization dichotomy in moment and Sobolev norms, Gunawardana--Turner--Barnett~\cite{GunawardanaTurnerBarnett2024} and Li--Dong--Ledwith--Khalaf~\cite{LiDongLedwithKhalaf2024} studied optimal spread asymptotics, and Becker--Tao--Yang~\cite{BeckerTaoYang2025} established optimal pointwise $O(|x|^{-2})$ Wannier decay constructions and asymptotics. Beyond the periodic setting, Marcelli--Moscolari--Panati~\cite{MarcelliMoscolariPanati2023} proved that algebraic localization of a generalized Wannier basis with decay exponent $s > 4$ forces Chern triviality, Lu--Stubbs~\cite{LuStubbs2024} sharpened this to $s > 1$ (corresponding to finite $(2 + \varepsilon)$-moment localization), Bols~\cite{Bols2026} established the exponential lattice localization dichotomy, and Hastings--Loring~\cite{HastingsLoring2010,LoringHastings2010} linked finite-volume disordered Chern bands to almost-commuting projected torus position operators via the Bott index.

This paper establishes sharp quantitative logarithmic lower bounds and matching upper constructions across four regimes: higher Chern-$k$ Voiculescu pairs with no coprimality restriction, finite-volume disordered 2D Chern insulators over arbitrary non-periodic orthonormal bases, representation-independent almost-commuting unitaries with nonzero Bott index, and higher-dimensional quantized complex projective spaces $\mathbb{CP}^d_N$ ($d \ge 2$). Throughout the paper, all complex inner products $\langle \cdot, \cdot\rangle$ are \emph{linear in the second argument}. We fix the universal spectral-gap penalty constant
\begin{equation}\label{eq:J-def}
  J := 4\!\left[\ln\frac{2}{1 + 1/\sqrt{2}} - \left(1 - \frac{1}{\sqrt{2}}\right)^2\right]
    = 0.29024298\dots,
\end{equation}
the certified torus bubble cutoff radius $R := 0.0317$, and the torus offset
\begin{equation}\label{eq:Ctor-def}
  C_{\mathrm{tor}} := 1 + \frac{1}{2}\ln\frac{8}{R^2} + J = 5.781402\dots < 5.79,
  \qquad 2\pi C_{\mathrm{tor}} = 36.3256\dots < 36.33.
\end{equation}

\subsection{Higher Chern-\texorpdfstring{$k$}{k} Voiculescu pairs}
For $N \ge 2$, let $U_N, V_N \in U(N)$ be Voiculescu's clock-and-shift unitaries defined on the standard basis $\{e_0, \dots, e_{N-1}\}$ of $\mathbb{C}^N$ by $U_N e_j = e^{2\pi i j/N} e_j$ and $V_N e_j = e_{j+1 \bmod N}$, obeying $U_N V_N = e^{2\pi i/N} V_N U_N$. For any integer $k \in \mathbb{Z}$, set $h := \min_{q \in \mathbb{Z}}|k - qN| \in \{0, 1, \dots, \lfloor N/2\rfloor\}$ and define the normalized squared Frobenius distances to commuting normal and commuting unitary pairs:
\begin{align*}
  E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k)
  &:= \min_{\substack{[A, B] = 0\\ A, B\text{ normal}}} \frac{1}{N}\bigl(\|U_N^k - A\|_F^2 + \|V_N - B\|_F^2\bigr)
   = \frac{2\pi}{N}\min_{W \in U(N)} C_N^{\mathrm{torus}}(W; k), \\
  E_{\mathrm{Voic}}^{\mathrm{unit}}(N; k)
  &:= \min_{\substack{[A, B] = 0\\ A, B \in U(N)}} \frac{1}{N}\bigl(\|U_N^k - A\|_F^2 + \|V_N - B\|_F^2\bigr),
\end{align*}
where $C_N^{\mathrm{torus}}(W; k) := \frac{1}{2\pi}\sum_{j=1}^N (2 - |\langle w_j, U_N^k w_j\rangle|^2 - |\langle w_j, V_N w_j\rangle|^2)$. Under the discrete Fourier transform $(F_N)_{rs} = N^{-1/2} e^{2\pi i rs/N}$, we have $F_N V_N F_N^\dagger = U_N$ and $F_N U_N F_N^\dagger = V_N^\dagger$, so $(U_N^k, V_N)$, $(U_N, V_N^k)$, and $(U_N^h, V_N)$ have identical commuting normal and commuting unitary approximation errors (vanishing when $h = 0$).

\begin{theorem}[Higher Chern-$k$ Quantitative Voiculescu Law]\label{thm:higher-voic}
There exists an absolute constant $C_{\mathrm{up}} > 0$ such that for \emph{every} integer $N \ge 2$ and \emph{every} $k \in \mathbb{Z}$ with $h := \min_{q \in \mathbb{Z}}|k - qN| \ge 1$ (with no coprimality assumption on $\gcd(k, N)$):
\begin{enumerate}
  \item \textbf{Uniform sharp two-sided law:}
  \begin{equation}\label{eq:higher-voic-two-sided}
    \frac{\pi h}{N}\ln\frac{N}{h} - 36.33\,\frac{h}{N}
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k)
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{unit}}(N; k)
    \;\le\; \frac{\pi h}{N}\ln\frac{N}{h} + C_{\mathrm{up}}\,\frac{h}{N}.
  \end{equation}
  In particular, uniformly along any sequence with $h/N \to 0$ ($h \ge 1$),
  \[
    \frac{N}{h\ln(N/h)}\,E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k) \;\longrightarrow\; \pi,
    \qquad
    \frac{N}{h\ln(N/h)}\,E_{\mathrm{Voic}}^{\mathrm{unit}}(N; k) \;\longrightarrow\; \pi.
  \]
  \item \textbf{Zero-offset all-$(N, k)$ floor:} For every $N \ge 2$ and every $k \in \mathbb{Z}$ with $h \ge 1$,
  \begin{equation}\label{eq:higher-voic-allnk}
    \min_{W \in U(N)} C_N^{\mathrm{torus}}(W; k) \;>\; \frac{h}{14}\ln\frac{N}{h},
    \qquad
    E_{\mathrm{Voic}}^{\mathrm{unit}}(N; k) \;\ge\; E_{\mathrm{Voic}}^{\mathrm{norm}}(N; k) \;>\; \frac{4}{9}\frac{h}{N}\ln\frac{N}{h}.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Finite-volume disordered 2D Chern insulators}
Let $\Lambda_L := (\mathbb{Z}/L\mathbb{Z})^2$ ($L \ge 2$) be the $L \times L$ discrete torus with metric $d_{\Lambda_L}(x, y) := \sqrt{d_L(x_1, y_1)^2 + d_L(x_2, y_2)^2}$ ($d_L(a, b) := \min(|a - b|, L - |a - b|)$), and let $\mathcal{H}_L := \ell^2(\Lambda_L; \mathbb{C}^M)$ ($M \ge 1$ internal orbitals per site). Define the commuting unitary torus position operators~\cite{Resta1998}
\[
  (Z_x \psi)(x_1, x_2) := e^{2\pi i x_1 / L}\psi(x_1, x_2),
  \qquad
  (Z_y \psi)(x_1, x_2) := e^{2\pi i x_2 / L}\psi(x_1, x_2).
\]
Let $P_L = P_L^\dagger = P_L^2$ be an orthogonal projection on $\mathcal{H}_L$ of rank $D_L := \Tr(P_L) \ge 1$ and filling $\nu_L := D_L / L^2 \le M$, with site-resolved $M \times M$ matrix kernel $P_L(x, y) \in M_M(\mathbb{C})$ and \emph{first-moment locality norm}
\[
  \Lambda_1(P_L) := \max_{x \in \Lambda_L} \sum_{y \in \Lambda_L} d_{\Lambda_L}(x, y)\,\|P_L(x, y)\|_{\op}.
\]
For any family $\{P_L\}$ obeying uniform exponential decay $\|P_L(x, y)\|_{\op} \le A_0 e^{-d_{\Lambda_L}(x, y)/\xi}$ (or uniform algebraic decay $\le A_0(1 + d_{\Lambda_L}(x, y))^{-\alpha}$ with $\alpha > 3$), $\Lambda_1(P_L)$ is bounded uniformly in $L$. Let $W_L : \mathbb{C}^{D_L} \to \mathcal{H}_L$ be an isometric inclusion onto $\Ran(P_L)$ ($W_L^\dagger W_L = I_{D_L}$, $W_L W_L^\dagger = P_L$), set $U_L := W_L^\dagger Z_x W_L$ and $V_L := W_L^\dagger Z_y W_L$, and when $U_L, V_L$ are invertible (automatic for $L > 2\pi \Lambda_1(P_L)$) let $\widetilde U_L := U_L(U_L^\dagger U_L)^{-1/2}$ and $\widetilde V_L := V_L(V_L^\dagger V_L)^{-1/2}$ be their polar unitaries. Whenever $\|[\widetilde U_L, \widetilde V_L]\|_{\op} < 2$, the finite-volume Bott index~\cite{LoringHastings2010} is the exact integer
\[
  \Bott(P_L) := \frac{1}{2\pi i}\Tr\log\bigl(\widetilde U_L \widetilde V_L \widetilde U_L^\dagger \widetilde V_L^\dagger\bigr) \;\in\; \mathbb{Z}
\]
(using the principal logarithm on $\mathbb{C} \setminus (-\infty, 0]$; note that reversing commutator order negates the sign, cf.~\cite{Exel1993,LoringHastings2010}). For any orthonormal basis $\{w_1, \dots, w_{D_L}\}$ of $\Ran(P_L)$, we adopt the chordal finite-volume torus localization spread functional (motivated by~\cite{MarzariVanderbilt1997,Resta1998})
\begin{equation}\label{eq:spread-def}
  \mathcal{S}_L\bigl(\{w_i\}_{i=1}^{D_L}\bigr)
  := \frac{L^2}{(2\pi)^2}\sum_{i=1}^{D_L} \Bigl(2 - |\langle w_i, Z_x w_i\rangle|^2 - |\langle w_i, Z_y w_i\rangle|^2\Bigr),
  \qquad
  \mathcal{S}_L(P_L) := \min_{\mathrm{ONB}(\Ran P_L)} \mathcal{S}_L\bigl(\{w_i\}\bigr).
\end{equation}

\begin{theorem}[Finite-Volume Disordered 2D Chern Insulator Arbitrary-Basis Spread Floor]\label{thm:disordered-chern}
Let $P_L$ be an orthogonal projection on $\ell^2(\Lambda_L; \mathbb{C}^M)$ with first-moment locality norm $\Lambda_1 := \Lambda_1(P_L) > 0$, filling $\nu_L := \Tr(P_L)/L^2$, and nonzero Bott index $C := \Bott(P_L) \ne 0$. Set $K_1 := 500$ and $K_2 := 768\pi^2$. Whenever
\begin{equation}\label{eq:L0-threshold}
  L \;\ge\; L_0(\Lambda_1, \nu_L) := \max\!\left(K_1 \Lambda_1,\; K_2 \sqrt{\nu_L}\,\Lambda_1^2\right),
\end{equation}
every orthonormal basis of $\Ran(P_L)$ satisfies
\begin{equation}\label{eq:chern-spread-lb}
  \frac{\mathcal{S}_L(P_L)}{L^2}
  \;\ge\; \frac{|C|}{2\pi}\ln L - \frac{|C|}{2\pi}\!\left(\ln\frac{2\Lambda_1(P_L)}{R} + J\right),
\end{equation}
where $R = 0.0317$ and $J = 0.29024298\dots$. Consequently, unconditionally for \emph{all} $L \ge 2$ whenever $\Bott(P_L) = C \ne 0$ is defined,
\begin{equation}\label{eq:chern-all-L}
  \frac{\mathcal{S}_L(P_L)}{L^2}
  \;\ge\; \frac{|C|}{2\pi}\ln L - \frac{|C|}{2\pi}\max\!\left(\ln\frac{2\Lambda_1(P_L)}{R} + J,\; \ln L_0(\Lambda_1, \nu_L)\right).
\end{equation}
Furthermore, the leading constant $\frac{|C|}{2\pi}$ is asymptotically sharp for every nonzero integer $C \in \mathbb{Z} \setminus \{0\}$: for $|C|$ decoupled copies of the 2D Qi--Wu--Zhang (QWZ) Chern insulator~\cite{QiWuZhang2006} at mass $m = -1$ ($M = 2|C|$, $\nu_L = |C|$, using complex conjugation when $C > 0$), one has $\sup_{L \ge 2} \Lambda_1(P_L^{\mathrm{QWZ}, C}) < \infty$, $\Bott(P_L^{\mathrm{QWZ}, C}) = C$ for all sufficiently large $L$, and an explicit south-pole vortex Wannier basis achieves
\begin{equation}\label{eq:qwz-ub}
  \frac{\mathcal{S}_L(P_L^{\mathrm{QWZ}, C})}{L^2} \;\le\; \frac{|C|}{2\pi}\ln L + O(|C|).
\end{equation}
\end{theorem}

\begin{corollary}[Uniformly Local Disordered Families]\label{cor:uniform-chern}
Let $\{P_L\}_{L \ge L_*}$ be any family of orthogonal projections on $\ell^2(\Lambda_L; \mathbb{C}^M)$ (with no periodicity or translation invariance) satisfying $\sup_L \Lambda_1(P_L) \le \Lambda_* < \infty$, $\sup_L \nu_L \le M$, and fixed nonzero Bott index $\Bott(P_L) = C \ne 0$. Then for all $L \ge L_0(\Lambda_*, M)$,
\[
  \frac{\mathcal{S}_L(P_L)}{L^2} \;\ge\; \frac{|C|}{2\pi}\ln L - \frac{|C|}{2\pi}\!\left(\ln\frac{2\Lambda_*}{R} + J\right),
  \qquad\text{so}\qquad
  \liminf_{L \to \infty}\frac{\mathcal{S}_L(P_L)}{L^2 \ln L} \;\ge\; \frac{|C|}{2\pi}.
\]
\end{corollary}

\subsection{Representation-independent quantitative Bott theorem}
For arbitrary unitaries $U, V \in U(D)$ ($D \ge 2$), define the unnormalized squared Frobenius distance to commuting normal pairs:
\[
  S_{\mathrm{norm}}(U, V) := \min_{\substack{[A, B] = 0\\ A, B\text{ normal}}}\bigl(\|U - A\|_F^2 + \|V - B\|_F^2\bigr)
  = \min_{W \in U(D)} \sum_{j=1}^D \bigl(2 - |\langle w_j, U w_j\rangle|^2 - |\langle w_j, V w_j\rangle|^2\bigr).
\]

\begin{theorem}[Representation-Independent Quantitative Bott Law]\label{thm:rep-indep-bott}
There exist absolute constants $\varepsilon_0 \in (0, \frac{1}{64}]$ and $C_1 > 0$ such that for \emph{any} integer $D \ge 2$ and \emph{any} unitaries $U, V \in U(D)$ with $\varepsilon := \|[U, V]\|_{\op} \in (0, \varepsilon_0)$, $\|[U, V]\|_F \le \frac{1}{32}$, and nonzero Bott index $k := \Bott(U, V) \ne 0$:
\begin{enumerate}
  \item \textbf{Universal commutator floor:} $\varepsilon \ge 2\sin\bigl(\frac{\pi |k|}{D}\bigr)$ (hence $D \varepsilon \ge 4|k|$).
  \item \textbf{Quantitative Hilbert--Schmidt localization bound:}
  \begin{equation}\label{eq:rep-indep-main}
    \left(\sqrt{S_{\mathrm{norm}}(U, V)} + \frac{\|[U, V]\|_F}{8\sqrt{\varepsilon}}\right)^2
    \;\ge\; \pi|k|\ln\frac{1}{\varepsilon} - C_1 |k| - 8\pi^2 D\varepsilon.
  \end{equation}
  \item \textbf{Asymptotic universality:} For any sequence of arbitrary unitaries $U_N, V_N \in U(N)$ with $\Bott(U_N, V_N) = k_N \ne 0$, $\|[U_N, V_N]\|_F \le \frac{1}{32}$, and $N\|[U_N, V_N]\|_{\op} = o\bigl(|k_N|\ln(1/\|[U_N, V_N]\|_{\op})\bigr)$,
  \begin{equation}\label{eq:rep-indep-asymp}
    \liminf_{N \to \infty} \frac{S_{\mathrm{norm}}(U_N, V_N)}{|k_N|\ln(1 / \|[U_N, V_N]\|_{\op})} \;\ge\; \pi.
  \end{equation}
  Moreover, for any fixed $k \ne 0$ and any sequence $U_N, V_N \in U(N)$ with $\Bott(U_N, V_N) = k$ and $\|[U_N, V_N]\|_{\op} = O(N^{-1 + o(1)})$ (i.e.\ $N\|[U_N, V_N]\|_{\op} = N^{o(1)}$),
  \begin{equation}\label{eq:rep-indep-fixedk}
    \liminf_{N \to \infty} \frac{S_{\mathrm{norm}}(U_N, V_N)}{\ln N} \;\ge\; \pi |k|.
  \end{equation}
\end{enumerate}
\end{theorem}

Removing all dimension dependence from the error term in~\eqref{eq:rep-indep-main} (for instance on padded direct sums $U_M \oplus D_1$ with $D \gg M$) remains open:

\begin{conjecture}[Dimension-Free Quantitative Bott Law]\label{conj:dim-free-bott}
There exists an absolute constant $C > 0$ such that for all $D \ge 2$ and all unitaries $U, V \in U(D)$ with $\varepsilon := \|[U, V]\|_{\op} < \frac{1}{2}$ and $\Bott(U, V) = k \ne 0$,
\[
  S_{\mathrm{norm}}(U, V) \;\ge\; \pi |k|\ln\frac{1}{\varepsilon} - C |k|.
\]
\end{conjecture}

\subsection{Higher-dimensional complex projective spaces \texorpdfstring{$\mathbb{CP}^d_N$}{CP\^{}d\_N}}
For integers $d \ge 1$ and $N \ge 1$, let $V_{N, d} := \Sym^N(\mathbb{C}^{d+1})$ ($D_{N, d} := \binom{N+d}{d}$) carry the irreducible symmetric-power representation of $\mathrm{SU}(d+1)$. Fix an orthonormal Hermitian basis $\{T_a\}_{a=1}^{d(d+2)}$ of $i\mathfrak{su}(d+1)$ with $\Tr_{\mathbb{C}^{d+1}}(T_a T_b) = \frac{1}{2}\delta_{ab}$, lifted to Hermitian operators $\hat T_a := \sum_{j=1}^N T_a^{(j)}$ on $V_{N, d}$ with quadratic Casimir $\sum_a \hat T_a^2 = C_2(N, d)\,I_{D_{N, d}}$, $C_2(N, d) := \frac{d N(N + d + 1)}{2(d + 1)}$. For any orthonormal basis $U = (v_1, \dots, v_{D_{N, d}})$ of $V_{N, d}$ with expectations $s_a(v_i) = \langle v_i, \hat T_a v_i\rangle$ and $1$-particle reduced density matrices $\rho_1(v_i) = \Tr_{2\dots N}(|v_i\rangle\langle v_i|)$ on $\mathbb{C}^{d+1}$, the normalized phase-space localization cost is
\[
  C_{N, d}(U) := \frac{2}{d N D_{N, d}}\sum_{i=1}^{D_{N, d}}\bigl[C_2(N, d) - |s(v_i)|^2\bigr]
  = 1 + \frac{N}{d D_{N, d}}\sum_{i=1}^{D_{N, d}}\bigl(1 - \Tr(\rho_1(v_i)^2)\bigr) \;\ge\; 1
\]
(which at $d = 1$, $N = 2j$ coincides with the fuzzy-sphere cost $C_j(U)$ of~\cite{HelminenFuzzySphere2026}). Define the dimension-independent universal Schur constant
\begin{equation}\label{eq:A-def}
  A := \sum_{\ell=1}^\infty \frac{\binom{2\ell}{\ell}}{4^\ell(2\ell - 1)\sqrt{\ell + 1}}
     = \frac{1}{\sqrt{\pi}}\int_0^\infty u^{-1/2} e^{-u}\bigl(1 - \sqrt{1 - e^{-u}}\bigr)\,du
     = 0.5363792268\dots < \frac{1}{\sqrt{2}}.
\end{equation}
Because $c_\ell := \frac{\binom{2\ell}{\ell}}{4^\ell(2\ell - 1)} > 0$ obeys $\sum_{\ell=1}^\infty c_\ell = 1$, the strict bound $A = \sum_{\ell \ge 1} \frac{c_\ell}{\sqrt{\ell + 1}} < \frac{1}{\sqrt{2}}\sum_{\ell \ge 1} c_\ell = \frac{1}{\sqrt{2}}$ holds immediately with no numerical approximation.

\begin{theorem}[Quantitative Logarithmic Localization Law on $\mathbb{CP}^d_N$]\label{thm:cpd}
For every complex dimension $d \ge 1$ and every degree $N \ge 1$ ($D_{N, d} = \binom{N+d}{d}$):
\begin{enumerate}
  \item \textbf{Exact sequential coherent-projection upper bound:} With harmonic number $H_D := \sum_{k=1}^D k^{-1}$,
  \begin{equation}\label{eq:cpd-ub}
    \min_{U \in U(D_{N, d})} C_{N, d}(U) \;\le\; 2(H_{D_{N, d}} - 1) \;=\; 2d\ln N + O_d(1).
  \end{equation}
  \item \textbf{Logarithmic lower bound with dimension-independent leading constant:} For every $d \ge 1$ and every $\eta \in (0, 1)$, there is an explicit constant $K(d, \eta) > 0$ (given in~\eqref{eq:cpd-explicit-K}) such that for all $N \ge 1$,
  \begin{equation}\label{eq:cpd-lb-finite}
    \min_{U \in U(D_{N, d})} C_{N, d}(U) \;\ge\; \frac{2(1 - A)^2}{1 + \eta}\ln N - K(d, \eta).
  \end{equation}
  In particular, for each fixed complex dimension $d \ge 1$, with the same dimension-independent lower coefficient $2(1 - A)^2$,
  \begin{equation}\label{eq:cpd-lb-asymp}
    0.429888\dots = 2(1 - A)^2
    \le \liminf_{N \to \infty}\frac{\min_{U} C_{N, d}(U)}{\ln N}
    \le \limsup_{N \to \infty}\frac{\min_{U} C_{N, d}(U)}{\ln N}
    \le 2d,
  \end{equation}
  where each minimum runs over $U \in U(D_{N, d})$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:cpd} upgrades the qualitative divergence $\min C_{N, d} \to +\infty$ of~\cite{HelminenFuzzySphere2026} to the exact logarithmic scale $\Theta_d(\ln N)$ for every fixed $d \ge 1$, while ruling out power-law growth via~\eqref{eq:cpd-ub}.

\begin{conjecture}[Sharp $\mathbb{CP}^d_N$ Constant]\label{conj:cpd-sharp}
For each fixed complex dimension $d \ge 1$, as $N \to \infty$,
\[
  \min_{U \in U(D_{N, d})} C_{N, d}(U) \;\sim\; \frac{1}{2}\ln N \;\sim\; \frac{1}{2d}\ln D_{N, d}.
\]
\end{conjecture}

\section{Multi-Channel Schur--Bott Engine, Bott--Loring Identity, and \texorpdfstring{$C^3$}{C3} Bubble}\label{sec:engine}

\subsection{Vector-valued multi-channel uncompressed Schur--Bott obstruction}
Let $(X, \mu)$ be a measure space, let $\mathcal{K}$ be a finite-dimensional auxiliary Hilbert space (taken as $\mathbb{C}$ in Theorem~\ref{thm:higher-voic}, $\mathbb{C}^M$ in Theorem~\ref{thm:disordered-chern}, and $\mathbb{C}^D$ in Theorem~\ref{thm:rep-indep-bott}), and let $W : \mathbb{C}^D \to L^2(X, \mu; \mathcal{K})$ be an isometry ($W^\dagger W = I_D$) with orthogonal projection $P_W := W W^\dagger$. Set $\mathcal{W} := I_2 \otimes W : \mathbb{C}^2 \otimes \mathbb{C}^D \to L^2(X, \mu; \mathbb{C}^2 \otimes \mathcal{K})$ and $\mathcal{P}_W := \mathcal{W}\mathcal{W}^\dagger = I_2 \otimes P_W$. For any measurable map $f : X \to S^2$, define the self-adjoint involution $(F\Psi)(x) := \bigl((\sigma\cdot f(x)) \otimes I_{\mathcal{K}}\bigr)\Psi(x)$ ($F^2 = I$) and its compressed Bott operator
\[
  H_W^{(f)} := \mathcal{W}^\dagger F \mathcal{W} = \sum_{a=1}^3 \sigma_a \otimes T_{f_a},
  \qquad T_{f_a} := W^\dagger (M_{f_a} \otimes I_{\mathcal{K}}) W.
\]
Then $I_{2D} - (H_W^{(f)})^2 = F_{\op}^\dagger F_{\op} \ge 0$, where $F_{\op} := (I - \mathcal{P}_W) F \mathcal{W}$, so $\delta_W(f) := \|I_{2D} - (H_W^{(f)})^2\|_{\op} = \|F_{\op}\|_{\op}^2 \in [0, 1]$. When $P_W$ is represented pointwise by an integral kernel $(P_W\Phi)(x) = \int_X K(x, y)\Phi(y)\,d\mu(y)$ with symmetric operator norm $\|K(x, y)\|_{\op} = \|K(y, x)\|_{\op}$ on a metric space $(X, d_X)$, any $L$-Lipschitz $f : X \to S^2$ satisfies, since $\|(\sigma\cdot v) \otimes K(x, y)\|_{\op} = |v|\,\|K(x, y)\|_{\op}$,
\begin{equation}\label{eq:schur-defect}
  \delta_W(f) \;\le\; L^2 S_W^2,
  \qquad S_W := \operatorname*{ess\,sup}_{x \in X}\int_X d_X(x, y)\,\|K(x, y)\|_{\op}\,d\mu(y).
\end{equation}

Fix an orthonormal basis $\{w_i\}_{i=1}^D$ of $\mathbb{C}^D$ and any unit vectors $p_1, \dots, p_D \in S^2$. Set $G := \sum_{i=1}^D (\sigma\cdot p_i) \otimes |w_i\rangle\langle w_i|$ on $\mathbb{C}^2 \otimes \mathbb{C}^D$, $P_\pm(F) := \frac{I \pm F}{2}$, $P_\pm(G) := \frac{I \pm G}{2}$, and
\[
  B := P_+(F)\,\mathcal{W}\,P_-(G) : \mathbb{C}^2 \otimes \mathbb{C}^D \longrightarrow L^2(X, \mu; \mathbb{C}^2 \otimes \mathcal{K}).
\]
Each $w_i$ induces a probability measure $d\mu_i(x) := \|(W w_i)(x)\|_{\mathcal{K}}^2\,d\mu(x)$ on $X$.

\begin{proposition}[Multi-Channel Vector-Valued Schur--Bott Obstruction]\label{prop:multi-channel}
Suppose $\delta \in [0, 1)$, $\delta_W(f) \le \delta$, and $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_W^{(f)}) \ge D + h$ for an integer $h \ge 1$. Set $t(\delta) := \sqrt{\frac{1 + \sqrt{1 - \delta}}{2}} \in (\frac{1}{\sqrt{2}}, 1]$ and $s(x, i) := \frac{|f(x) - p_i|^2}{4} \in [0, 1]$. Then
\begin{equation}\label{eq:multi-fourth}
  \sum_{i=1}^D \int_X s(x, i)^2\,d\mu_i(x) \;\ge\; h\!\left(t(\delta) - \frac{1}{2}\right)^2 = h\!\left(\frac{1}{4} - \psi(\delta)\right),
\end{equation}
where $\psi(\delta) := \frac{1}{4} - (t(\delta) - \frac{1}{2})^2 = \frac{\delta}{4 t(\delta)(1 + t(\delta))}$ is increasing on $[0, 1]$ and satisfies
\begin{equation}\label{eq:J-int}
  2\int_0^1 \frac{\psi(\delta)}{\delta}\,d\delta \;=\; J \;=\; 0.29024298\dots
\end{equation}
\end{proposition}
\begin{proof}
Set $V_+ := \Ran(\mathbf{1}_{(0, \infty)}(H_W^{(f)}))$ ($\dim V_+ \ge D + h$) and $V_- := \Ran(P_-(G))$ ($\dim V_- = D$). Inside $\mathbb{C}^2 \otimes \mathbb{C}^D$, $\dim(V_+ \cap V_-) \ge (D + h) + D - 2D = h$. For every unit vector $\xi \in V_+ \cap V_-$, $P_-(G)\xi = \xi$, $\mathcal{W}$ is an isometry, and $H_W^{(f)} \ge \sqrt{1 - \delta}\,I$ on $V_+$, so
\[
  \|B\xi\|^2 = \langle \mathcal{W}\xi,\, P_+(F)\mathcal{W}\xi\rangle = \frac{1 + \langle\xi, H_W^{(f)}\xi\rangle}{2} \;\ge\; \frac{1 + \sqrt{1 - \delta}}{2} = t(\delta)^2.
\]
By Courant--Fischer min-max, the top $h$ singular values of $B$ satisfy $\sigma_1(B) \ge \dots \ge \sigma_h(B) \ge t(\delta)$.

Using the Borel lift $g : S^2 \to \mathrm{SU}(2)$ satisfying $g(w)\sigma_z g(w)^\dagger = \sigma\cdot w$, explicitly
\[
  g(w) := \frac{1}{\sqrt{2(1+w_3)}}\begin{pmatrix} 1+w_3 & -(w_1-iw_2)\\ w_1+iw_2 & 1+w_3\end{pmatrix}
  \quad (w \ne (0, 0, -1)),
  \qquad
  g(0, 0, -1) := \begin{pmatrix} 0 & -1\\ 1 & 0\end{pmatrix},
\]
conjugating $B$ by the unitaries $(U_F\Psi)(x) = (g(f(x))^\dagger \otimes I_{\mathcal{K}})\Psi(x)$ and $U_G = \sum_{i=1}^D g(p_i)^\dagger \otimes |w_i\rangle\langle w_i|$ reduces $B$ to a single spinor-block operator $\widetilde B : \mathbb{C}^D \to L^2(X, \mu; \mathcal{K})$ given by
\[
  (\widetilde B c)(x) = \sum_{i=1}^D k_{12}(x, i)\,W_{xi}\,c_i,
  \qquad k(x, i) := g(f(x))^\dagger g(p_i) \in \mathrm{SU}(2),
  \qquad W_{xi} := (W w_i)(x) \in \mathcal{K},
\]
where $|k_{12}(x, i)|^2 = s(x, i)$. Split $\widetilde B = \widetilde B_{\mathrm{short}} + \widetilde B_{\mathrm{long}}$ with entrywise scalar multipliers $1 - \sqrt{s(x, i)}$ and $\sqrt{s(x, i)}$. By the exact $\mathrm{SU}(2)$ Wigner--Jacobi expansion~\cite[Lemma~4.3]{HelminenFuzzySphere2026}, $1 - \sqrt{s} = \sum_{\ell=0}^\infty a_\ell P_\ell^{(1,0)}(1 - 2s)$ with $a_0 = \frac{1}{5}$, $a_\ell = \frac{12(\ell+1)}{(2\ell-1)(2\ell+1)(2\ell+3)(2\ell+5)} > 0$ ($\ell \ge 1$), $\sum_{\ell=0}^\infty a_\ell = \frac{1}{2}$, and $k_{12}(x, i) P_\ell^{(1,0)}(1 - 2s(x, i)) = \langle \Psi_\ell(x), \Phi_\ell(i)\rangle_{\mathcal{H}_\ell}$ for unit vectors $\Psi_\ell(x) := \rho_{\ell+1/2}(g(f(x))) e_{+1/2}$ and $\Phi_\ell(i) := \rho_{\ell+1/2}(g(p_i)) e_{-1/2}$ in $\mathcal{H}_\ell = \Sym^{2\ell+1}(\mathbb{C}^2)$. For each $\ell \ge 0$, define $M_\ell : \mathbb{C}^D \to L^2(X, \mu; \mathcal{K})$ by
\[
  (M_\ell c)(x) := \sum_{i=1}^D \langle \Psi_\ell(x), \Phi_\ell(i)\rangle_{\mathcal{H}_\ell}\,W_{xi}\,c_i,
\]
so $\widetilde B_{\mathrm{short}} = \sum_{\ell=0}^\infty a_\ell M_\ell$. Choosing an orthonormal basis $\{u_\alpha\}_{\alpha=1}^{2\ell+2}$ of $\mathcal{H}_\ell$, for any unit $\phi \in L^2(X, \mu; \mathcal{K})$ and unit $c \in \mathbb{C}^D$, setting $\phi_\alpha(x) := \langle u_\alpha, \Psi_\ell(x)\rangle\,\phi(x) \in \mathcal{K}$ and $(c_\alpha)_i := \langle u_\alpha, \Phi_\ell(i)\rangle\,c_i \in \mathbb{C}$ gives (since $\|W\|_{\op} = 1$, $\langle\cdot,\cdot\rangle$ is linear in the second argument, and $\sum_\alpha \|\phi_\alpha(x)\|_{\mathcal{K}}^2 = \|\Psi_\ell(x)\|^2 \|\phi(x)\|_{\mathcal{K}}^2 = \|\phi(x)\|_{\mathcal{K}}^2$ pointwise)
\[
  |\langle \phi, M_\ell c\rangle_{L^2(X, \mu; \mathcal{K})}|
  = \left|\sum_{\alpha=1}^{2\ell+2} \langle \phi_\alpha, W c_\alpha\rangle\right|
  \le \left(\sum_\alpha \|\phi_\alpha\|_{L^2}^2\right)^{1/2}\left(\sum_\alpha \|c_\alpha\|_{\mathbb{C}^D}^2\right)^{1/2} = 1.
\]
Hence $\|M_\ell\|_{\op} \le 1$ independently of $\dim\mathcal{K}$, and $\|\widetilde B_{\mathrm{short}}\|_{\op} \le \sum_{\ell=0}^\infty a_\ell = \frac{1}{2}$. By Weyl's singular-value inequality, $\sigma_m(\widetilde B_{\mathrm{long}}) \ge \sigma_m(\widetilde B) - \|\widetilde B_{\mathrm{short}}\|_{\op} \ge t(\delta) - \frac{1}{2} > 0$ for all $1 \le m \le h$. Summing squares yields
\[
  \sum_{i=1}^D \int_X s(x, i)^2\,d\mu_i(x)
  = \sum_{i=1}^D \|\widetilde B_{\mathrm{long}} e_i\|_{L^2(X, \mu; \mathcal{K})}^2
  = \|\widetilde B_{\mathrm{long}}\|_F^2
  \ge \sum_{m=1}^h \sigma_m(\widetilde B_{\mathrm{long}})^2
  \ge h\!\left(t(\delta) - \frac{1}{2}\right)^2.
\]
The integral~\eqref{eq:J-int} is proved in~\cite[Proposition~4.5]{HelminenFuzzySphere2026}.
\end{proof}

\subsection{An elementary Frobenius-norm proof of the Bott--Loring index identity}
Fix the $C^2$ quintic Hermite ramp $\zeta(s) := 10 s^3 - 15 s^4 + 6 s^5$ on $[0, 1]$ ($\zeta(0) = \zeta'(0) = \zeta''(0) = 0$, $\zeta(1) = 1$, $\zeta'(1) = \zeta''(1) = 0$, $\zeta(\frac{1}{2}) = \frac{1}{2}$, $\max_{[0, 1]} \zeta' = \frac{15}{8}$, $\max_{[0, 1]} |\zeta''| = \frac{10}{\sqrt{3}}$). Define the $1$-periodic $C^2$ angle $\theta : \mathbb{T} \to [0, \pi]$ by $\theta(x) = 0$ on $[-\frac{1}{8}, \frac{1}{8}]$, $\theta(x) = \pi\zeta(4(x - \frac{1}{8}))$ on $[\frac{1}{8}, \frac{3}{8}]$, $\theta(x) = \pi$ on $[\frac{3}{8}, \frac{5}{8}]$, and $\theta(x) = \pi(1 - \zeta(4(x - \frac{5}{8})))$ on $[\frac{5}{8}, \frac{7}{8}]$. Set
\begin{equation}\label{eq:c2-loring-profiles}
  f_1(x) := \frac{1 + \cos\theta(x)}{2}, \qquad
  g_{\mathrm{L}}(x) := \frac{1}{2}\sin\theta(x)\,\mathbf{1}_{[\frac{5}{8}, \frac{7}{8}]}(x), \qquad
  h_{\mathrm{L}}(x) := \frac{1}{2}\sin\theta(x)\,\mathbf{1}_{[\frac{1}{8}, \frac{3}{8}]}(x).
\end{equation}
Then $f_1, g_{\mathrm{L}}, h_{\mathrm{L}} \in C^2(\mathbb{T})$, $f_1^2 + g_{\mathrm{L}}^2 + h_{\mathrm{L}}^2 = f_1$, $g_{\mathrm{L}} h_{\mathrm{L}} = 0$, $\|\theta'\|_\infty = A_0 := \frac{15\pi}{2}$, and $\|\theta''\|_\infty = B_0 := \frac{160\pi}{\sqrt{3}}$. Differentiating gives $\Lip(f_1), \Lip(g_{\mathrm{L}}), \Lip(h_{\mathrm{L}}) \le \frac{15\pi}{4}$, $\Lip(h_{\mathrm{L}}^2) \le \frac{15\pi}{8}$, and from $(h_{\mathrm{L}}^2)'' = \bigl(\frac{1}{2}\cos(2\theta)(\theta')^2 + \frac{1}{4}\sin(2\theta)\theta''\bigr)\mathbf{1}_{[\frac{1}{8}, \frac{3}{8}]}$,
\[
  \|(h_{\mathrm{L}}^2)''\|_\infty \;\le\; \frac{A_0^2}{2} + \frac{B_0}{4} \;=\; 350.1345\dots < 351.
\]
Setting $\phi(x) := 6 f_1(x)(h_{\mathrm{L}}^2)'(x)$, we have $\int_0^1 \phi(x)\,dx = 6\int_1^0 t(1 - 2t)\,dt = 1$ and, without intermediate rounding,
\[
  \|\phi'\|_\infty \;\le\; 6\!\left(\frac{15\pi}{4}\cdot\frac{15\pi}{8} + \frac{A_0^2}{2} + \frac{B_0}{4}\right) \;=\; 2517.1815\dots < 2518.
\]
For any pair of unitaries $U, V \in U(D)$, form the Hermitian Loring quasi-projection and Hamiltonian
\begin{equation}\label{eq:Hlor-def}
  \widetilde P(U, V) := \begin{pmatrix} f_1(U) & g_{\mathrm{L}}(U) + h_{\mathrm{L}}(U) V \\ g_{\mathrm{L}}(U) + V^\dagger h_{\mathrm{L}}(U) & I_D - f_1(U) \end{pmatrix},
  \qquad H_{\mathrm{Lor}}(U, V) := 2\widetilde P(U, V) - I_{2D}.
\end{equation}

\begin{proposition}[Elementary Bott--Loring Index Identity]\label{prop:bott-loring}
For every $D \ge 1$ and every pair of unitaries $U, V \in U(D)$ obeying $\|[U, V]\|_F \le \frac{1}{32}$, the matrix $H_{\mathrm{Lor}}(U, V)$ is invertible (with $H_{\mathrm{Lor}}(U, V)^2 \ge \frac{1}{2} I_{2D}$) and satisfies the exact integer equality
\begin{equation}\label{eq:bott-loring-eq}
  \operatorname{rank}\mathbf{1}_{(0, \infty)}\bigl(H_{\mathrm{Lor}}(U, V)\bigr) - D \;=\; \Bott(U, V).
\end{equation}
\end{proposition}
\begin{proof}
If $[U, V] = 0$, simultaneous diagonalization reduces $H_{\mathrm{Lor}}(U, V)$ to a direct sum of $2 \times 2$ traceless involutions $H_j = \sigma\cdot f_{\mathrm{lor}}(x_j, y_j)$ (each with eigenvalues $\pm 1$), so both sides of~\eqref{eq:bott-loring-eq} equal $0$. Assume therefore $\|[U, V]\|_F > 0$.

Write $a := f_1(U)$, $b := g_{\mathrm{L}}(U) + h_{\mathrm{L}}(U) V$, and $E := \widetilde P^2 - \widetilde P$. Direct block multiplication using $f_1^2 + g_{\mathrm{L}}^2 + h_{\mathrm{L}}^2 = f_1$ and $g_{\mathrm{L}} h_{\mathrm{L}} = 0$ gives
\[
  E_{11} = [g_{\mathrm{L}}(U), V^\dagger] h_{\mathrm{L}}(U) + h_{\mathrm{L}}(U)[V, g_{\mathrm{L}}(U)], \qquad
  E_{22} = V^\dagger [h_{\mathrm{L}}(U)^2, V], \qquad
  E_{12} = h_{\mathrm{L}}(U)[f_1(U), V],
\]
with $E_{21} = E_{12}^\dagger$. Diagonalize $U = \operatorname{diag}(e^{2\pi i x_1}, \dots, e^{2\pi i x_D})$ ($x_j \in [0, 1)$), and for each $(j, k)$ let $\Delta_{kj} \in (-\frac{1}{2}, \frac{1}{2}]$ satisfy $x_k \equiv x_j + \Delta_{kj} \pmod 1$. By Jordan's inequality $|e^{2\pi i \Delta} - 1| = 2|\sin(\pi\Delta)| \ge 4|\Delta|$,
\begin{equation}\label{eq:delta-fro}
  \sum_{j, k = 1}^D |V_{kj}|^2 \Delta_{kj}^2 \;\le\; \frac{1}{16}\sum_{j, k = 1}^D |V_{kj}|^2 |e^{2\pi i x_k} - e^{2\pi i x_j}|^2 \;=\; \frac{1}{16}\|[U, V]\|_F^2.
\end{equation}
Consequently $\|[\varphi(U), V]\|_F \le \frac{\Lip(\varphi)}{4}\|[U, V]\|_F$ for any Lipschitz $\varphi : \mathbb{T} \to \mathbb{R}$. Since $\|h_{\mathrm{L}}\|_\infty = \frac{1}{2}$, we obtain $\|E_{12}\|_F \le \frac{15\pi}{32}\|[U, V]\|_F$, $\|E_{11}\|_F \le \frac{15\pi}{16}\|[U, V]\|_F$, and $\|E_{22}\|_F \le \frac{15\pi}{32}\|[U, V]\|_F$, whence
\[
  \|E\|_{\op} \;\le\; \|E\|_F \;=\; \sqrt{\|E_{11}\|_F^2 + \|E_{22}\|_F^2 + 2\|E_{12}\|_F^2}
  \;\le\; \frac{15\pi\sqrt{7}}{32}\|[U, V]\|_F \;<\; 4\|[U, V]\|_F \;\le\; \frac{1}{8}.
\]
Thus $H_{\mathrm{Lor}}^2 = I_{2D} + 4 E \ge \frac{1}{2} I_{2D}$ is strictly invertible, $\|H_{\mathrm{Lor}}\|_{\op} \le \sqrt{3/2} < 1.23$, and the spectral projection $P := \mathbf{1}_{(0, \infty)}(H_{\mathrm{Lor}}) = \mathbf{1}_{(1/2, \infty)}(\widetilde P)$ obeys the convergent functional-calculus expansion (from $\frac{1 + \sgn(2x - 1)}{2} - x = \frac{2x - 1}{2}((1 - 4\Delta)^{-1/2} - 1)$ at $\Delta = x - x^2$)
\[
  P - \widetilde P \;=\; H_{\mathrm{Lor}}\sum_{m=1}^\infty \frac{1}{2}\binom{2m}{m}(-E)^m.
\]
For $m \ge 2$, using $|\Tr(H_{\mathrm{Lor}} (-E)^m)| \le \|H_{\mathrm{Lor}}\|_{\op}\|E\|_F^2 \|E\|_{\op}^{m-2}$ and $\sum_{m \ge 2}\frac{1}{2}\binom{2m}{m}(1/8)^{m-2} = 32(\sqrt{2} - \frac{5}{4}) < 5.3$ gives
\[
  \Bigl|\Tr(P) - D - \Tr\bigl(H_{\mathrm{Lor}}(-E)\bigr)\Bigr|
  \;<\; 1.23 \cdot 5.3 \cdot 16\|[U, V]\|_F^2 \;<\; 105\|[U, V]\|_F^2,
\]
since $\Tr(\widetilde P) = \Tr(f_1(U) + I_D - f_1(U)) = D$.

For the $m = 1$ trace, note $E_{11} - E_{22} = [b, b^\dagger]$, $E_{12} = [a, b]$, and $E_{21} = [b^\dagger, a]$; cyclicity of the trace yields $\Tr((2a - I)[b, b^\dagger]) = 2\Tr(a[b, b^\dagger])$ and $\Tr(b E_{21}) = \Tr(b^\dagger E_{12}) = \Tr(a[b, b^\dagger])$, so $\Tr(H_{\mathrm{Lor}}(-E)) = 6\Tr(a(b^\dagger b - b b^\dagger))$. Because $g_{\mathrm{L}} h_{\mathrm{L}} = 0$ and $f_1, g_{\mathrm{L}}, h_{\mathrm{L}}$ commute, $\Tr(f_1 g_{\mathrm{L}} V^\dagger h_{\mathrm{L}}) = \Tr(h_{\mathrm{L}} f_1 g_{\mathrm{L}} V^\dagger) = 0$ and $\Tr(f_1 h_{\mathrm{L}} V g_{\mathrm{L}}) = 0$, leaving the exact identity
\[
  \Tr\bigl(H_{\mathrm{Lor}}(-E)\bigr)
  = 6\Tr\Bigl(f_1(U)\bigl(V^\dagger h_{\mathrm{L}}(U)^2 V - h_{\mathrm{L}}(U)^2\bigr)\Bigr)
  = 6\sum_{j, k = 1}^D |V_{kj}|^2 f_1(x_j)\bigl(h_{\mathrm{L}}(x_k)^2 - h_{\mathrm{L}}(x_j)^2\bigr).
\]
By Taylor's theorem on $\mathbb{R}$ for $h_{\mathrm{L}}^2 \in C^2(\mathbb{T})$, $|h_{\mathrm{L}}(x_k)^2 - h_{\mathrm{L}}(x_j)^2 - (h_{\mathrm{L}}^2)'(x_j)\Delta_{kj}| \le \frac{351}{2}\Delta_{kj}^2$. Since $\phi(x) = 6 f_1(x)(h_{\mathrm{L}}^2)'(x)$ has $\int_0^1 \phi = 1$, there exists a $1$-periodic $\psi \in C^2(\mathbb{T})$ with $\psi'(x) = \phi(x) - 1$ and $\|\psi''\|_\infty = \|\phi'\|_\infty < 2518$. Using $\sum_{j, k}|V_{kj}|^2(\psi(x_k) - \psi(x_j)) = \Tr(V^\dagger\psi(U)V - \psi(U)) = 0$ and $|\psi(x_k) - \psi(x_j) - \psi'(x_j)\Delta_{kj}| \le \frac{2518}{2}\Delta_{kj}^2$, we obtain by~\eqref{eq:delta-fro}
\[
  \left|\Tr\bigl(H_{\mathrm{Lor}}(-E)\bigr) - \sum_{j, k = 1}^D |V_{kj}|^2 \Delta_{kj}\right|
  \;\le\; \frac{6\cdot 351 + 2518}{32}\|[U, V]\|_F^2 \;<\; 145\|[U, V]\|_F^2.
\]
Finally, $W := V^\dagger U V U^\dagger = V^\dagger(U V U^\dagger V^\dagger)V$ is unitary, unitarily equivalent to $U V U^\dagger V^\dagger$, and obeys $\|W - I_D\|_F = \|[U, V]\|_F \le \frac{1}{32} < 2$. Its diagonal entries in the $U$-eigenbasis are $W_{jj} = \sum_k |V_{kj}|^2 e^{2\pi i \Delta_{kj}}$, and $|e^{2\pi i\Delta} - 1 - 2\pi i\Delta| \le 2\pi^2\Delta^2$ gives $|\frac{1}{2\pi i}\Tr(W - I_D) - \sum_{j,k}|V_{kj}|^2\Delta_{kj}| \le \frac{\pi}{16}\|[U, V]\|_F^2 < 0.2\|[U, V]\|_F^2$. Meanwhile every eigenvalue $e^{i\gamma_r}$ of $W$ obeys $|i\gamma_r - (e^{i\gamma_r} - 1)| \le \frac{1}{2}\gamma_r^2 \le \frac{\pi^2}{8}|e^{i\gamma_r} - 1|^2$, so $|\Bott(U, V) - \frac{1}{2\pi i}\Tr(W - I_D)| \le \frac{\pi}{16}\|W - I_D\|_F^2 < 0.2\|[U, V]\|_F^2$. Summing all errors yields
\[
  \bigl|\Tr(P) - D - \Bott(U, V)\bigr| \;<\; 251\|[U, V]\|_F^2 \;\le\; \frac{251}{1024} \;<\; \frac{1}{4}.
\]
Because both $\Tr(P) - D$ and $\Bott(U, V)$ are integers, they are equal.
\end{proof}

\subsection{The \texorpdfstring{$C^3$}{C3} degree-7 Hermite stereographic bubble and homotopy links}
Fix $\rho := 0.24$, $r_0 := 0.16$, $R := 0.0317$, and the degree-7 Hermite polynomial $e(u) := 1 - 35 u^4 + 84 u^5 - 70 u^6 + 20 u^7$ on $[0, 1]$, defining $\eta(t) := 1$ on $[0, \rho]$, $\eta(t) := e((t - \rho)/\rho)$ on $(\rho, 2\rho)$, and $\eta(t) := 0$ on $[2\rho, \infty)$. For any center $a \in \mathbb{T}^2$ and scale $r \in (0, r_0]$, representing $x - a \pmod{\mathbb{Z}^2}$ by $z = (z_1, z_2) \in [-\frac{1}{2}, \frac{1}{2})^2$ with $t := |z|$, define $f_{a, r} : \mathbb{T}^2 \to S^2$ by
\begin{equation}\label{eq:c3-bubble}
  f_{a, r}(x) := \begin{cases}
    \left(\dfrac{2 r z_1}{r^2 + t^2},\; \dfrac{-2 r z_2}{r^2 + t^2},\; \dfrac{r^2 - t^2}{r^2 + t^2}\right), & t \le \rho, \\[8pt]
    \left(\dfrac{2 w_1}{|w|^2 + 1},\; \dfrac{2 w_2}{|w|^2 + 1},\; \dfrac{|w|^2 - 1}{|w|^2 + 1}\right), & t > \rho,
  \end{cases}
  \qquad w(z) := \eta(t)\frac{r}{t^2}(z_1, -z_2).
\end{equation}
Also define the $C^2$ Loring symbol $f_{\mathrm{lor}}(x, y) := (2 g_{\mathrm{L}}(x) + 2 h_{\mathrm{L}}(x)\cos 2\pi y,\; -2 h_{\mathrm{L}}(x)\sin 2\pi y,\; 2 f_1(x) - 1)$ using~\eqref{eq:c2-loring-profiles}, the QWZ map $g_{\mathrm{QWZ}}(x, y) := (\sin 2\pi x,\; -\sin 2\pi y,\; \cos 2\pi x + \cos 2\pi y - 1)$, $f_{\mathrm{QWZ}} := g_{\mathrm{QWZ}}/|g_{\mathrm{QWZ}}|$, and the rotation $R_0(X, Y, Z) := (-Z, -Y, -X) \in \mathrm{SO}(3)$. For a $1$-periodic scalar function $\varphi : \mathbb{T} \to \mathbb{C}$, define the weighted Fourier seminorm $\|\varphi\|_{\mathcal{A}_1} := \sum_{m \in \mathbb{Z}} |m|\,|\hat\varphi(m)|$; for a vector-valued map $f : \mathbb{T}^2 \to \mathbb{R}^3$ with $x$-Fourier coefficients $\hat f_m(y) \in \mathbb{C}^3$, define $M_1(f) := \sum_{m \in \mathbb{Z}} |m|\sup_{y \in \mathbb{T}} \|\hat f_m(y)\|_2$.

\begin{lemma}[Regularity, Homotopy Bounds, Fourth-Moment Kernel, and Fourier Seminorms]\label{lem:c3-bubble}
Let $q(x, y) := |e^{2\pi i x_1} - e^{2\pi i y_1}|^2 + |e^{2\pi i x_2} - e^{2\pi i y_2}|^2$, $g(t) := \frac{t}{1 + t/2}$, and $s_{a, r}(x, y) := \frac{1}{4}|f_{a, r}(x) - f_{a, r}(y)|^2$. Then:
\begin{enumerate}
  \item \textbf{$C^3$ regularity and Lipschitz bound:} $f_{a, r} \in C^3(\mathbb{T}^2; S^2)$, $\|Df_{a, r}(z)\|_{\op} \le \frac{4 r}{\rho^2}$ on $\rho < t < 2\rho$, and $\Lip(f_{a, r}) \le \frac{2}{r}$ for all $r \in (0, r_0]$.
  \item \textbf{Certified fourth-moment kernel bound:} For every $x, y \in \mathbb{T}^2$,
  \begin{equation}\label{eq:torus-kernel}
    I_R(x, y) := \int_0^R \frac{dr}{r}\iint_{\mathbb{T}^2} s_{a, r}(x, y)^2\,da \;\le\; \frac{1}{8\pi}\,g\bigl(q(x, y)\bigr).
  \end{equation}
  \item \textbf{Uniformly Lipschitz homotopy chain $f_{\mathrm{lor}} \sim f_{\mathrm{QWZ}} \sim f_{a, r}$:} There is a piecewise-smooth homotopy $s \in [0, 1] \mapsto f_s$ from $f_{\mathrm{lor}}$ through $R_0 f_{\mathrm{QWZ}}(\cdot - (\frac{1}{4}, \frac{1}{2}))$, $f_{\mathrm{QWZ}}$, and $f_{(0, 0), r_0}$ to $f_{a, r}$ whose every intermediate map satisfies $\Lip(f_s) \le \max(\frac{15\pi}{\sqrt{2}}, \frac{2}{r_0\sin(0.16\pi)}, \frac{2}{r}) \le \max(33.33, 25.95, \frac{2}{r})$, and whose fixed initial segment $f_{\mathrm{lor}} \to f_{(0, 0), r_0}$ satisfies $\sup_s M_1(f_s) \le M_{\mathrm{hom}} < \infty$ for an absolute constant $M_{\mathrm{hom}}$.
  \item \textbf{Analytic weighted Fourier bounds:} The Loring profiles~\eqref{eq:c2-loring-profiles} obey
  \begin{equation}\label{eq:loring-a1}
    \|g_{\mathrm{L}}\|_{\mathcal{A}_1},\; \|h_{\mathrm{L}}\|_{\mathcal{A}_1} \;<\; 6, \qquad \|f_1\|_{\mathcal{A}_1} \;<\; 9, \qquad M_1(f_{\mathrm{lor}}) \;<\; 42,
  \end{equation}
  and there exists an absolute constant $C_{\mathrm{W}} > 0$ such that $M_1(f_{a, r}) \le \frac{C_{\mathrm{W}}}{r}$ for all $a \in \mathbb{T}^2$ and $r \in (0, r_0]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $e^{(j)}(0) = e^{(j)}(1) = 0$ for $j = 1, 2, 3$ and $2\rho = 0.48 < \frac{1}{2}$, $f_{a, r} \in C^3(\mathbb{T}^2; S^2)$. On $t \le \rho$, $\|Df_{a, r}\|_{\op} = \frac{2r}{r^2 + t^2} \le \frac{2}{r}$. On $\rho < t < 2\rho$, write $t = \rho(1 + u)$ ($u \in (0, 1)$). Since $e'(u) = -140 u^3(1 - u)^3 \le 0$ and $e(u) \in [0, 1]$ is decreasing, the polar stretches of $w$ are $|w'(t)| = \frac{r}{\rho^2}\frac{e(u) - (1 + u)e'(u)}{(1 + u)^2}$ and $|w(t)|/t = \frac{r}{\rho^2}\frac{e(u)}{(1 + u)^2} \le |w'(t)|$, while stereographic projection $w \mapsto \frac{(2w, |w|^2 - 1)}{|w|^2 + 1}$ has operator norm $\frac{2}{1 + |w|^2} \le 2$. Hence $\|Df_{a, r}\|_{\op} \le \frac{r}{\rho^2} B(u)$, where
\[
  B(u) := \frac{2 e(u)}{(1 + u)^2} + \gamma(u), \qquad \gamma(u) := \frac{280 u^3(1 - u)^3}{1 + u}.
\]
Direct differentiation gives $\gamma'(u) = -280 u^2(1 - u)^2(5 u^2 + 4 u - 3)/(1 + u)^2$, so $\gamma$ increases on $[0, u_*]$ and decreases on $[u_*, 1]$, where $u_* = \frac{\sqrt{19} - 2}{5} = 0.4717\dots$ and $\gamma(u_*) = 2.9442\dots < 2.95$. Splitting $[0, 1]$ into three subintervals using monotonicity of $e$ and $\gamma$:
\begin{itemize}[nosep,leftmargin=1.6em]
  \item on $[0, \frac{1}{4}]$: $B(u) \le 2 + \gamma(\frac{1}{4}) = 2 + \frac{189}{128} < 3.48 < 4$;
  \item on $[\frac{1}{4}, \frac{1}{3}]$: $B(u) \le \frac{2}{(5/4)^2} + \gamma(\frac{1}{3}) = 1.28 + \frac{560}{243} < 3.59 < 4$;
  \item on $[\frac{1}{3}, 1]$: $B(u) \le \frac{2 e(1/3)}{(4/3)^2} + \gamma(u_*) = \frac{226}{243} + \gamma(u_*) < 0.94 + 2.95 = 3.89 < 4$.
\end{itemize}
Thus $\|Df_{a, r}\|_{\op} \le \frac{4 r}{\rho^2}$ on $(\rho, 2\rho)$, and $\frac{4 r}{\rho^2} \le \frac{2}{r}$ holds for all $r \le \frac{\rho}{\sqrt{2}} = 0.1697\dots$, hence for all $r \le r_0 = 0.16$.

(2) Because $4 < 12.5 = 2/(1 - 0.60)^2$, on $t \ge (1 - \alpha)\rho$ ($\alpha = 0.60$) we have $\|Df_{0, r}\|_{\op} \le \frac{L_\alpha r}{\rho^2}$ with $L_\alpha = 12.5$, while everywhere on $\mathbb{T}^2$ (by continuity at $t = 0$, where $\frac{1}{4}|f_{0, r}(0) - (0, 0, -1)|^2 = 1 = \frac{r^2}{r^2 + 0^2}$) we have $\frac{1}{4}|f_{0, r}(z) - (0, 0, -1)|^2 \le \frac{r^2}{r^2 + t^2}$ (since $e(u) \in [0, 1]$ gives $\frac{|w|^2}{1 + |w|^2} \le \frac{(r/t)^2}{1 + (r/t)^2} = \frac{r^2}{r^2 + t^2}$ for $t > \rho$). Appendix~\ref{app:kernel} gives the complete self-contained proof of~\eqref{eq:torus-kernel} under these exact two hypotheses (cf.~\cite[Theorem~1.6, Step~3]{HelminenFuzzySphere2026}).

(3) Write $x' = x - \frac{1}{4}$, $y' = y - \frac{1}{2}$, so $R_0 g_{\mathrm{QWZ}}(x', y') = (1 + \cos 2\pi y - \sin 2\pi x,\; -\sin 2\pi y,\; \cos 2\pi x)$. Checking the four $x$-intervals: on $[-\frac{1}{8}, \frac{1}{8}]$, $f_{\mathrm{lor}} = (0, 0, 1)$ gives dot product $\cos 2\pi x \ge \frac{1}{\sqrt{2}}$; on $[\frac{3}{8}, \frac{5}{8}]$, $f_{\mathrm{lor}} = (0, 0, -1)$ gives $-\cos 2\pi x \ge \frac{1}{\sqrt{2}}$; on $[\frac{5}{8}, \frac{7}{8}]$, $\sin\theta \ge 0$, $1 + \cos 2\pi y - \sin 2\pi x \ge \frac{1}{\sqrt{2}}$, and $\zeta(\frac{1}{2}) = \frac{1}{2}$ ensures $\cos\theta\cos 2\pi x \ge 0$ throughout; on $[\frac{1}{8}, \frac{3}{8}]$, $\sin\theta[1 + (1 - \sin 2\pi x)\cos 2\pi y] + \cos\theta\cos 2\pi x \ge \frac{1}{\sqrt{2}}\sin\theta \ge 0$. Hence the normalized linear homotopy $f_{\mathrm{lor}} \to R_0 f_{\mathrm{QWZ}}(\cdot - (\frac{1}{4}, \frac{1}{2}))$ stays of length $\ge \frac{1}{\sqrt{2}}$; since $\Lip(f_{\mathrm{lor}}) \le \max(\|\theta'\|_\infty, 2\pi) = \frac{15\pi}{2}$ and $\Lip(f_{\mathrm{QWZ}}) \le 2\sqrt{2}\pi$, its Lipschitz constant is at most $\frac{15\pi}{\sqrt{2}} < 33.33$. Rotating $R_0 \to I_3$, translating $(\frac{1}{4}, \frac{1}{2}) \to (0, 0)$, linearly homotoping $f_{\mathrm{QWZ}} \to f_{(0, 0), r_0}$ (Lipschitz $\le \frac{2}{r_0\sin(0.16\pi)} < 25.95$ by~\cite[Theorem~1.6, Step~2(d)]{HelminenFuzzySphere2026}), and shrinking/translating $(0, r_0) \to (a, r)$ complete the Lipschitz chain. Moreover, on the fixed segment $f_{\mathrm{lor}} \to f_{(0, 0), r_0}$, every map $f_s(\cdot, y)$ is globally $C^2$ and piecewise $C^3$ in $x$ with uniformly positive normalization denominators ($\ge \frac{1}{\sqrt{2}}$ on Link~3 and $\ge \sin(0.16\pi)$ on Link~4), so $B_3 := \sup_{s, y}\|\partial_x^3 f_s(\cdot, y)\|_{L^1(\mathbb{T})} < \infty$. Integrating by parts three times on the smooth pieces (boundary terms cancel by $C^2$ continuity) gives $\|\hat f_{s, m}(y)\|_2 \le B_3/(2\pi |m|)^3$ for $m \ne 0$, whence $\sup_s M_1(f_s) \le \frac{2 B_3}{(2\pi)^3}\sum_{m \ge 1} m^{-2} =: M_{\mathrm{hom}} < \infty$.

(4) For any $\varphi \in C^2(\mathbb{T})$, Cauchy--Schwarz and Parseval give
\[
  \|\varphi\|_{\mathcal{A}_1}
  = \sum_{m \ne 0} |m|\,|\hat\varphi(m)|
  \;\le\; \left(\sum_{m \ne 0} m^{-2}\right)^{1/2}\left(\sum_{m \ne 0} m^4 |\hat\varphi(m)|^2\right)^{1/2}
  = \frac{\|\varphi''\|_{L^2(\mathbb{T})}}{4\sqrt{3}\pi}.
\]
Direct polynomial integration gives $\int_0^1 \zeta'(s)^4\,ds = \frac{9000}{2431}$ and $\int_0^1 \zeta''(s)^2\,ds = \frac{120}{7}$. On a single ramp of length $\frac{1}{4}$ ($\theta'(x) = \pm 4\pi\zeta'(s)$ and $\theta''(x) = \pm 16\pi\zeta''(s)$, with $+$ on the increasing ramp and $-$ on the descending ramp), $\|\theta'^2\|_{L^2} = 8\pi^2\sqrt{9000/2431}$ and $\|\theta''\|_{L^2} = 8\pi\sqrt{120/7}$. Since $|g_{\mathrm{L}}''|, |h_{\mathrm{L}}''| \le \frac{1}{2}(\theta'^2 + |\theta''|)$ on one ramp and $f_1''$ is supported on two congruent ramps,
\[
  \|g_{\mathrm{L}}''\|_{L^2},\; \|h_{\mathrm{L}}''\|_{L^2}
  \;\le\; 4\pi^2\sqrt{\frac{9000}{2431}} + 4\pi\sqrt{\frac{120}{7}} \;<\; 128,
  \qquad
  \|f_1''\|_{L^2} \;\le\; \sqrt{2}\cdot 128 \;<\; 181.1,
\]
whence $\|g_{\mathrm{L}}\|_{\mathcal{A}_1}, \|h_{\mathrm{L}}\|_{\mathcal{A}_1} < \frac{128}{4\sqrt{3}\pi} < 5.9 < 6$, $\|f_1\|_{\mathcal{A}_1} < \frac{181.1}{4\sqrt{3}\pi} < 8.4 < 9$, and $M_1(f_{\mathrm{lor}}) \le 2\|f_1\|_{\mathcal{A}_1} + 2\|g_{\mathrm{L}}\|_{\mathcal{A}_1} + 2\|h_{\mathrm{L}}\|_{\mathcal{A}_1} < 42$. Finally, for $f_{0, r}$ (translated to $a = 0$), writing $f_{0, r}(x, y) = \Phi(x/r, y/r)$ on $|(x, y)| \le \rho$ and using $e \in C^3$ on $\rho < |(x, y)| < 2\rho$ gives $\sup_y \|\partial_x f_{0, r}(\cdot, y)\|_{L^1} \le C_1$ and $\sup_y \|\partial_x^3 f_{0, r}(\cdot, y)\|_{L^1} \le C_3 / r^2$. Set $M := \lceil r^{-1}\rceil \le 2/r$. Integrating by parts once for $1 \le |m| \le M$ and three times for $|m| > M$ (using $\sum_{m > M} m^{-2} \le M^{-1} \le r$) gives
\[
  M_1(f_{0, r})
  \;\le\; 2 M \cdot \frac{C_1}{2\pi} + 2\cdot\frac{C_3}{(2\pi)^3 r^2}\sum_{m > M} m^{-2}
  \;\le\; \left(\frac{2 C_1}{\pi} + \frac{C_3}{4\pi^3}\right)\frac{1}{r} \;=:\; \frac{C_{\mathrm{W}}}{r}. \qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:higher-voic}: Higher Chern-\texorpdfstring{$k$}{k} Voiculescu Law}\label{sec:higher-voic}

By $U_N^N = I_N$, adjoint symmetry, and Fourier equivalence $F_N(U_N^h, V_N) F_N^\dagger = (V_N^{-h}, U_N)$, it suffices to prove the lower bounds on $(U_N, V_N^h)$ ($1 \le h \le \lfloor N/2\rfloor$) with basis cost
\[
  \widetilde C_N^{\mathrm{torus}}(W; h) := \frac{1}{2\pi}\sum_{j=1}^N \Bigl(2 - |\langle w_j, U_N w_j\rangle|^2 - |\langle w_j, V_N^h w_j\rangle|^2\Bigr)
  = C_N^{\mathrm{torus}}(F_N^\dagger W; h),
\]
and the upper bound directly on $(U_N^h, V_N)$.

\subsection{Anisotropic Jacobi-theta frame and sharp lower bound}
For $\Omega = (x, y) \in \mathbb{R}^2$ and aspect parameter $\alpha > 0$, define $|\tilde\Omega^{(\alpha)}\rangle \in \mathbb{C}^N$ componentwise ($j = 0, \dots, N - 1$) by
\[
  \tilde\Omega^{(\alpha)}_j := \left(\frac{2\alpha}{N}\right)^{1/4} \sum_{m \in \mathbb{Z}} \exp\!\left(-\pi\alpha N\left(\frac{j}{N} - x + m\right)^2 - 2\pi i N y\left(\frac{j}{N} + m\right)\right).
\]
As in~\cite[Theorem~1.6, Step~1]{HelminenFuzzySphere2026}, $|\tilde\Omega^{(\alpha)}\rangle\langle\tilde\Omega^{(\alpha)}|$ is strictly $\mathbb{Z}^2$-periodic on $\mathbb{T}^2$. Fix the fundamental domain $[0, 1)^2$ to define the coherent isometry $(W^{(\alpha)} v)(\Omega) := \sqrt{N}\langle\tilde\Omega^{(\alpha)}, v\rangle \in L^2(\mathbb{T}^2, dx\,dy)$ and Berezin--Toeplitz operators $T^{(\alpha)}_\phi := (W^{(\alpha)})^\dagger M_\phi W^{(\alpha)} = N\iint_{\mathbb{T}^2} \phi(\Omega)|\tilde\Omega^{(\alpha)}\rangle\langle\tilde\Omega^{(\alpha)}|\,dx\,dy$. Integrating over $y \in [0, 1]$ enforces $j + Nm - (j' + Nm') = 0$ (resp.\ $h$) for $\phi = 1, e^{2\pi i x}$ (resp.\ $e^{2\pi i h y}$), and unfolding the $m$-sum + $x$-integral to $\mathbb{R}$ gives, exact for every $N \ge 1$ and $\alpha > 0$,
\[
  (W^{(\alpha)})^\dagger W^{(\alpha)} = I_N, \qquad
  T^{(\alpha)}_{e^{2\pi i x}} = e^{-\frac{\pi}{2\alpha N}} U_N, \qquad
  T^{(\alpha)}_{e^{2\pi i h y}} = e^{-\frac{\pi \alpha h^2}{2 N}} V_N^h.
\]
Setting $\alpha := 1/h$ equalizes both damping factors:
\begin{equation}\label{eq:aniso-toeplitz}
  T^{(1/h)}_{e^{2\pi i x}} = e^{-\frac{\pi h}{2 N}} U_N, \qquad
  T^{(1/h)}_{e^{2\pi i h y}} = e^{-\frac{\pi h}{2 N}} V_N^h.
\end{equation}
Setting $n = j + Nm \in \mathbb{Z}$, $r = m' - m \in \mathbb{Z}$, and applying Poisson summation in $n$ to $\langle\tilde\Omega^{(\alpha)}|\tilde\Omega'^{(\alpha)}\rangle$ cancels $(\frac{2\alpha}{N})^{1/2}(\frac{N}{2\alpha})^{1/2} = 1$ identically and yields
\[
  \bigl|\langle\tilde\Omega^{(1/h)}|\tilde\Omega'^{(1/h)}\rangle\bigr|
  \;\le\; \sum_{r, s \in \mathbb{Z}} \exp\!\left(-\frac{\pi N}{2 h}\Bigl[(x - x' + r)^2 + \bigl(h(y - y' - s)\bigr)^2\Bigr]\right).
\]
Endow $\mathbb{T}^2$ with the anisotropic metric $d_{(1/h)}((x, y), (x', y')) := \sqrt{d_{\mathbb{T}}(x, x')^2 + (h\,d_{\mathbb{T}}(y, y'))^2}$. Unfolding $(x' - r, y' + s) \mapsto (u, v) \in \mathbb{R}^2$ and substituting $\tilde v = h v$ yields the Schur row bound
\begin{equation}\label{eq:aniso-schur}
  S_{N, 1/h} \;\le\; \frac{N}{h}\iint_{\mathbb{R}^2} \sqrt{u^2 + \tilde v^2}\,e^{-\frac{\pi N}{2 h}(u^2 + \tilde v^2)}\,du\,d\tilde v \;=\; \sqrt{\frac{2 h}{N}}.
\end{equation}
For any $L$-Lipschitz $f : (\mathbb{T}^2, d_{\mathbb{T}^2}) \to S^2$, its pullback $f^{(h)}(x, y) := f(x, h y \bmod 1)$ is $L$-Lipschitz with respect to $d_{(1/h)}$, so~\eqref{eq:schur-defect} gives $\delta_{W^{(1/h)}}(f^{(h)}) \le \frac{2 h L^2}{N}$.

\begin{proof}[Proof of the Lower Bounds in Theorem~\ref{thm:higher-voic}]
Assume first $N/h > 8/R^2 = 7{,}961.07\dots$ (for $2 \le N/h \le 8/R^2$, $\frac{1}{2}\ln(N/h) - C_{\mathrm{tor}} < 0 < \widetilde C_N^{\mathrm{torus}}(W; h)$ trivially). We verify $\operatorname{rank}\mathbf{1}_{(0,\infty)}(H_{W^{(1/h)}}^{(f_{a, r}^{(h)})}) = N + h$ for every $a \in \mathbb{T}^2$ and $r \in (\sqrt{8h/N}, r_0]$:
\begin{enumerate}[(a),nosep,leftmargin=1.8em]
  \item \emph{Exact Loring rank-$(N+h)$ projection ($N \ge 8h$):} Using~\eqref{eq:c2-loring-profiles}, set $f_2^{(h)}(x) := 1 - f_1(x + h/N)$ for $x \in [0, \frac{1}{2})$ and $1 - f_1(x)$ for $x \in [\frac{1}{2}, 1)$. Because $\frac{h}{N} \le \frac{1}{8}$, the shifted support $[\frac{1}{8} - \frac{h}{N}, \frac{3}{8} - \frac{h}{N}]$ of $h_{\mathrm{L}}(x + h/N)$ lies in $[0, \frac{1}{2})$ and is disjoint from $\operatorname{supp}(g_{\mathrm{L}}) = [\frac{5}{8}, \frac{7}{8}]$. Using $(V_N^h)^\dagger \phi(U_N) V_N^h = \phi(e^{2\pi i h/N} U_N)$,
  \[
    P_{N, h} := \begin{pmatrix} f_1(U_N) & g_{\mathrm{L}}(U_N) + h_{\mathrm{L}}(U_N) V_N^h \\ g_{\mathrm{L}}(U_N) + (V_N^h)^\dagger h_{\mathrm{L}}(U_N) & f_2^{(h)}(U_N) \end{pmatrix}
  \]
  satisfies $P_{N, h}^2 = P_{N, h} = P_{N, h}^\dagger$ identically (regardless of $\gcd(h, N)$), and its trace telescopes over $0 \le j < M := \lceil N/2\rceil$ to
  \[
    \Tr(P_{N, h}) = N + \sum_{j=0}^{h-1} f_1(j/N) - \sum_{j=M}^{M+h-1} f_1(j/N) = N + h,
  \]
  since $j/N < h/N \le \frac{1}{8}$ (where $f_1 = 1$) and $\frac{1}{2} \le \frac{j}{N} \le \frac{N+1}{2N} + \frac{h-1}{N} \le \frac{5}{8}$ (where $f_1 = 0$). Thus $H_{\mathrm{Loring}, h} := 2 P_{N, h} - I_{2N}$ has $H_{\mathrm{Loring}, h}^2 = I_{2N}$ and $\operatorname{rank}\mathbf{1}_{(0,\infty)}(H_{\mathrm{Loring}, h}) = N + h$.
  \item \emph{Gaussian convolution ($H_{\mathrm{Loring}, h} \to H_{W^{(1/h)}}^{(f_{\mathrm{lor}}^{(h)})}$):} By $y$-orthogonality of $|\tilde\Omega^{(1/h)}\rangle$, $T^{(1/h)}_{\phi(x)}$ is diagonal with $(T^{(1/h)}_{\phi(x)})_{jj} = \sqrt{\frac{2N}{h}}\int_{\mathbb{R}} \phi(\frac{j}{N} - t) e^{-2\pi (N/h) t^2}\,dt$, and $T^{(1/h)}_{\psi(x) e^{2\pi i h y}} = \tilde\psi(U_N) V_N^h$ with $\tilde\psi(\frac{j}{N}) = e^{-\frac{\pi h}{2N}}\sqrt{\frac{2N}{h}}\int_{\mathbb{R}} \psi(\frac{j - h/2}{N} - t) e^{-2\pi (N/h) t^2}\,dt$. Using $\Lip(f_1), \Lip(g_{\mathrm{L}}), \Lip(h_{\mathrm{L}}) \le \frac{15\pi}{4}$ and $\sqrt{\frac{2N}{h}}\int_{\mathbb{R}} |t| e^{-2\pi (N/h) t^2}\,dt = (\pi\sqrt{2N/h})^{-1}$ yields $\|H_{W^{(1/h)}}^{(f_{\mathrm{lor}}^{(h)})} - H_{\mathrm{Loring}, h}\|_{\op} \le \frac{22.5}{\sqrt{2N/h}} + \frac{12\pi h}{N} < 1$ for all $N/h \ge 325$ (at $325$, the bound is $< 0.9986 < 1$).
  \item \emph{Pullback homotopy ($f_{\mathrm{lor}}^{(h)} \to f_{a, r}^{(h)}$):} Pulling back the homotopy of Lemma~\ref{lem:c3-bubble}(3) along $(x, y) \mapsto (x, h y \bmod 1)$ keeps $\delta \le \frac{2 h L^2}{N} < 1$ whenever $N/h \ge 2{,}222 > 2(33.33)^2$ and $r > \sqrt{8h/N}$.
\end{enumerate}

Fix any orthonormal basis $W = (w_1, \dots, w_N) \in U(N)$ with $u_j := \langle w_j, U_N w_j\rangle$, $v_j := \langle w_j, V_N^h w_j\rangle$, polar directions $\hat u_j = e^{2\pi i \hat x_j} := u_j/|u_j|$ (taking $\hat u_j := 1$ if $u_j = 0$) and $\hat v_j = e^{2\pi i \hat y_j} := v_j/|v_j|$ ($\hat v_j := 1$ if $v_j = 0$), and centers $p_j := f_{a, r}(\hat x_j, \hat y_j)$. Define the integrated fourth-moment functional
\[
  \mathcal{I}_h := \int_{\sqrt{8h/N}}^R \frac{dr}{r}\iint_{\mathbb{T}^2} da \sum_{j=1}^N \iint_{\mathbb{T}^2} s_{a, r}\bigl((x, h y \bmod 1), (\hat x_j, \hat y_j)\bigr)^2\,d\mu_j(x, y).
\]
Integrating Proposition~\ref{prop:multi-channel} with surplus $h$ and $\bar\delta_h(r) := \frac{8h}{N r^2}$ gives
\[
  \mathcal{I}_h
  \;\ge\; h\int_{\sqrt{8h/N}}^R \left(\frac{1}{4} - \psi(\bar\delta_h(r))\right)\frac{dr}{r}
  \;>\; \frac{h}{8}\ln\frac{N R^2}{8 h} - \frac{h J}{4}.
\]
In the opposite direction, Tonelli's theorem, Lemma~\ref{lem:c3-bubble}(2), Jensen's inequality for concave $g$, subadditivity $g(a_j + b_j) \le g(a_j) + g(b_j)$, and $g(t) \le t - \frac{t^2}{4}$ on $[0, 2]$ applied to the exact Husimi means $a_j = 2(1 - e^{-\frac{\pi h}{2N}}|u_j|)$ and $b_j = 2(1 - e^{-\frac{\pi h}{2N}}|v_j|)$ from~\eqref{eq:aniso-toeplitz} give
\begin{align*}
  \mathcal{I}_h
  &\;\le\; \frac{1}{8\pi}\sum_{j=1}^N \bigl(g(a_j) + g(b_j)\bigr)
   \;\le\; \frac{1}{8\pi}\sum_{j=1}^N \bigl(2 - e^{-\frac{\pi h}{N}}(|u_j|^2 + |v_j|^2)\bigr) \\
  &\;\le\; \frac{1}{4}\widetilde C_N^{\mathrm{torus}}(W; h) + \frac{N}{8\pi}\cdot\frac{2\pi h}{N}
   \;=\; \frac{1}{4}\widetilde C_N^{\mathrm{torus}}(W; h) + \frac{h}{4}.
\end{align*}
Comparing both bounds on $\mathcal{I}_h$ and multiplying by $4$ yields $\widetilde C_N^{\mathrm{torus}}(W; h) \ge \frac{h}{2}\ln\frac{N}{h} - C_{\mathrm{tor}} h$, proving the lower half of~\eqref{eq:higher-voic-two-sided}.

For the zero-offset bound~\eqref{eq:higher-voic-allnk}, set $\theta := \frac{\pi h}{N} \in (0, \frac{\pi}{2}]$. For any unit $w \in \mathbb{C}^N$, write $u := \langle w, U_N w\rangle = |u|e^{i\alpha}$, $v := \langle w, V_N^h w\rangle = |v|e^{i\beta}$, $\tilde U := e^{-i\alpha} U_N$, $\tilde V := e^{-i\beta} V_N^h$, $C_A := \frac{\tilde U + \tilde U^\dagger}{2}$, $A := \frac{\tilde U - \tilde U^\dagger}{2i}$, $C_B := \frac{\tilde V + \tilde V^\dagger}{2}$, $B := \frac{\tilde V - \tilde V^\dagger}{2i}$, and $d := 2 - |u|^2 - |v|^2$. When $\theta = \frac{\pi}{2}$ ($N = 2h$), $\tilde U \tilde V = -\tilde V \tilde U$ gives $C_A C_B + C_B C_A = 0$, so $(\cos\varphi\,C_A + \sin\varphi\,C_B)^2 = \cos^2\varphi\,C_A^2 + \sin^2\varphi\,C_B^2 \le I_N$ for every $\varphi \in \mathbb{R}$, forcing $|u|^2 + |v|^2 \le 1$ and $d \ge 1$. When $\theta \in (0, \frac{\pi}{2})$, $\tilde U \tilde V = e^{2i\theta}\tilde V \tilde U$ gives $i[A, B] = \tan\theta\,(C_A C_B + C_B C_A)$; writing $s := \langle w, (A^2 + B^2) w\rangle \le d$ and using $|u||v| \ge 1 - d$ and $|2\operatorname{Re}\langle (C_A - |u|)w, (C_B - |v|)w\rangle| \le d - s$ yields $s \ge \tan\theta\,(2 - 3d + s)$, whence $d \ge \frac{2\tan\theta}{1 + 2\tan\theta}$ for $\theta \le \frac{\pi}{4}$ and $d \ge \frac{2}{3}$ for $\theta \in (\frac{\pi}{4}, \frac{\pi}{2})$. Summing over $N$ basis vectors gives $\widetilde C_N^{\mathrm{torus}}(W; h) \ge h F_{\mathrm{RS}}(N/h)$, where $F_{\mathrm{RS}}(2) = \frac{1}{\pi}$, $F_{\mathrm{RS}}(r) = \frac{r}{3\pi}$ for $r \in (2, 4)$, and $F_{\mathrm{RS}}(r) = (\frac{\pi}{r}\cot\frac{\pi}{r} + \frac{2\pi}{r})^{-1}$ for $r \ge 4$. Writing $x = \frac{\pi}{r} \in (0, \frac{\pi}{4}]$, $\frac{d}{dx}(x\cot x + 2x) = \frac{\sin x\cos x - x}{\sin^2 x} + 2 = 2 - \frac{x - \frac{1}{2}\sin 2x}{\sin^2 x} > 2 - \frac{2x^3/3}{4x^2/\pi^2} > 0$, so $F_{\mathrm{RS}}(r)$ is strictly increasing on $[4, \infty)$. Checking $r = 2$, $r \in (2, 4)$ ($\frac{r}{3\pi\ln r} \ge \frac{e}{3\pi} > 0.288$), $r \in [4, 256)$ ($\ge F_{\mathrm{RS}}(4)/\ln 256 > 0.0765$), $r \in [256, 65536)$ ($\ge F_{\mathrm{RS}}(256)/\ln 65536 > 0.0880$), and $r \ge 65536$ ($\max(0.9999, \frac{1}{2}\ln r - C_{\mathrm{tor}})/\ln r \ge \frac{0.9999}{2(0.9999 + C_{\mathrm{tor}})} = 0.07372\dots > \frac{1}{14}$) yields~\eqref{eq:higher-voic-allnk} since $\frac{\pi}{7} > \frac{4}{9}$.
\end{proof}

\subsection{Contiguous \texorpdfstring{$h$}{h}-block Zak-vortex upper bound}
\begin{proof}[Proof of the Upper Bound in Theorem~\ref{thm:higher-voic}]
Work on $(U_N^h, V_N)$. If $N < 4h$, setting $A = I_N$ and $B = V_N$ gives commuting unitaries with $E_{\mathrm{Voic}}^{\mathrm{unit}}(N; h) \le \frac{1}{N}\|U_N^h - I_N\|_F^2 \le 4 < \frac{16 h}{N}$. Assume therefore $N \ge 4h$, and set $m := \lfloor\sqrt{N/h}\rfloor \ge 2$, $\widetilde N := N/h \in [m^2, (m+1)^2)$, and $N = h q + r_0$ with $q = \lfloor\widetilde N\rfloor \ge m^2$ and $0 \le r_0 < h$. Partition $\{0, \dots, N - 1\}$ into $h$ contiguous blocks $I_0, \dots, I_{h-1}$ of lengths $n_c = q + \mathbf{1}_{\{c < r_0\}} = m^2 + \rho_c$ ($0 \le \rho_c \le 2m + 1$) starting at $s_c := \sum_{b < c} n_b$.

Because $U_N^h$ is diagonal, it decouples across $\mathbb{C}^N = \bigoplus_{c=0}^{h-1}\mathbb{C}^{n_c}$ with zero error, acting on $|s_c + j\rangle$ ($0 \le j < n_c$) as $e^{2\pi i h s_c / N} e^{2\pi i j / \widetilde N}$. On each block $I_c \cong \mathbb{C}^{m^2} \oplus \mathbb{C}^{\rho_c}$, let $W_\chi^{(m^2)} \in U(m^2)$ be the quarter-shifted Chern-$1$ Zak-vortex unitary of~\cite[Theorem~1.6, Step~5]{HelminenFuzzySphere2026} (with commuting unitaries $A_{m^2}, B_{m^2}$ obeying $\|U_{m^2} - A_{m^2}\|_F^2 + \|V_{m^2} - B_{m^2}\|_F^2 \le 2\pi\ln m + C_0$), and let $F_{\rho_c}$ diagonalize the cyclic shift $V_{\rho_c}$ on $\mathbb{C}^{\rho_c}$ (empty if $\rho_c = 0$). Set $W := \bigoplus_{c=0}^{h-1}(W_\chi^{(m^2)} \oplus F_{\rho_c}) \in U(N)$, and define commuting unitaries $A, B \in U(N)$ diagonal in $W$ by $B|_{I_c} := B_{m^2} \oplus V_{\rho_c}$, $A|_{\mathbb{C}^{\rho_c}} := e^{2\pi i h s_c / N} I_{\rho_c}$, and $A w_{k, \ell}^{(c)} := e^{2\pi i h s_c / N} e^{2\pi i \ell m / \widetilde N} w_{k, \ell}^{(c)}$ on $\mathbb{C}^{m^2}$. On each block $I_c$:
\begin{enumerate}[(i),nosep,leftmargin=1.8em]
  \item \emph{$V_N$ on $I_c$:} If $h = 1$ and $\rho_0 = 0$ ($N = m^2$), $V_N = V_{m^2}$ identically (exact cut cost $0$). If $h = 1$ and $\rho_0 > 0$, $V_N$ differs from $V_{m^2} \oplus V_{\rho_0}$ only at $|m^2 - 1\rangle$ (which maps into $\mathbb{C}^{\rho_0} \perp \mathbb{C}^{m^2}$, adding $\le 2$) and at $|N - 1\rangle$ (which maps to $|0\rangle \perp \mathbb{C}^{\rho_0}$, contributing $2$), giving $\|(V_N - B)\|_F^2 \le \|V_{m^2} - B_{m^2}\|_F^2 + 4$. If $h \ge 2$, the block end $|s_c + n_c - 1\rangle$ maps into $I_{c+1 \bmod h} \perp I_c$ (contributing $2$ by Pythagoras) and, when $\rho_c > 0$, the internal seam $|s_c + m^2 - 1\rangle$ maps into $\mathbb{C}^{\rho_c} \perp \mathbb{C}^{m^2}$ (adding $\le 2$). Thus $\|(V_N - B)|_{I_c}\|_F^2 \le \|V_{m^2} - B_{m^2}\|_F^2 + 4$ in every case (and when $N = h m^2$, $\|V_N - \bigoplus_{c=0}^{h-1} V_{m^2}\|_F^2 = 2h\,\mathbf{1}_{\{h \ge 2\}}$ is exact, adding at most $2$ per block).
  \item \emph{$U_N^h$ on $\mathbb{C}^{\rho_c}$:} Every $j \in [m^2, n_c)$ satisfies $j \le n_c - 1 \le q \le \widetilde N$, so $0 \le 1 - j/\widetilde N \le (\widetilde N - m^2)/\widetilde N < (2m + 1)/m^2 \le 3/m$, giving $|e^{2\pi i j/\widetilde N} - 1| \le 6\pi/m$ and $\|(U_N^h - A)|_{\mathbb{C}^{\rho_c}}\|_F^2 \le (2m + 1)\frac{36\pi^2}{m^2} = O(1/m)$.
  \item \emph{$U_N^h$ on $\mathbb{C}^{m^2}$:} For each $a \in \{0, \dots, m - 1\}$ and $k \in \mathbb{Z}_m$, let $d = d_a(k) \in \mathbb{Z}$ be the unique signed representative satisfying $-\frac{m^2}{2} \le a + m d < \frac{m^2}{2}$. Writing $\widetilde N = m^2 + \tilde r$ with real $\tilde r \in [0, 2m + 1)$ and $\tilde\beta := 2\pi\tilde r/\widetilde N \le 5\pi/m$, the Parseval calculation of~\cite[Theorem~1.6, Step~5(iv)]{HelminenFuzzySphere2026} holds without integrality of $\widetilde N$: every nonwrapping pair shrinks its angle by $m^2/\widetilde N \le 1$, and every wrapping pair ($|d| \ge 1$) adds at most $2\tilde\beta\frac{4\pi|d|}{m} + \tilde\beta^2 \le \frac{65\pi^2|d|}{m^2}$, yielding $\|(U_N^h - A)|_{\mathbb{C}^{m^2}}\|_F^2 - \|U_{m^2} - A_{m^2}\|_F^2 \le O(\frac{\ln m}{m})$.
\end{enumerate}
Summing over $c = 0, \dots, h - 1$ yields $\|U_N^h - A\|_F^2 + \|V_N - B\|_F^2 \le h(2\pi\ln m + O(1)) = h(\pi\ln(N/h) + O(1))$, and dividing by $N$ completes~\eqref{eq:higher-voic-two-sided}.
\end{proof}

\section{Proof of Theorem~\ref{thm:disordered-chern}: Disordered 2D Chern Insulator Spread Floor}\label{sec:chern}

\begin{proof}[Proof of Theorem~\ref{thm:disordered-chern}]
Let $W_L : \mathbb{C}^{D_L} \to \ell^2(\Lambda_L; \mathbb{C}^M)$ be an isometric inclusion onto $\Ran(P_L)$, with $P_L = W_L W_L^\dagger$, $Q_L := I - P_L$, $\Lambda_1 := \Lambda_1(P_L) > 0$, $U_L = W_L^\dagger Z_x W_L$, and $V_L = W_L^\dagger Z_y W_L$.

\medskip
\noindent\textbf{Step 1: Locality bounds on commutators and polar unitaries.}
The kernel of $[Z_x, P_L]$ is $(e^{2\pi i x_1/L} - e^{2\pi i y_1/L}) P_L(x, y)$ (and analogously for $[Z_y, P_L]$). Since $|e^{2\pi i x_\alpha/L} - e^{2\pi i y_\alpha/L}| \le \frac{2\pi}{L} d_{\Lambda_L}(x, y)$ and $\|P_L(y, x)\|_{\op} = \|P_L(x, y)\|_{\op}$, Schur's test gives
\[
  c := \max_{\alpha \in \{x, y\}} \|[Z_\alpha, P_L]\|_{\op} \;\le\; \frac{2\pi\Lambda_1}{L}.
\]
Because $I_{D_L} - U_L^\dagger U_L = W_L^\dagger [P_L, Z_x]^\dagger [P_L, Z_x] W_L$ (and similarly for $U_L U_L^\dagger, V_L^\dagger V_L, V_L V_L^\dagger$), for $L \ge L_0 \ge 500\Lambda_1$ we have $c < \frac{1}{2}$, so $U_L, V_L$ are invertible and their polar unitaries $\widetilde U_L, \widetilde V_L$ obey
\[
  \|\widetilde U_L - U_L\|_{\op},\; \|\widetilde V_L - V_L\|_{\op}
  \;\le\; \frac{c^2}{1 + \sqrt{1 - c^2}}
  \;\le\; \frac{4\pi^2\Lambda_1^2}{L^2}.
\]
Moreover, using $[Z_x, Z_y] = 0$, $Q_L Z_\alpha W_L = [Z_\alpha, P_L] W_L$, and $W_L^\dagger Z_\alpha Q_L = -W_L^\dagger [Z_\alpha, P_L]$, we have
\[
  [U_L, V_L] = W_L^\dagger(Z_y Q_L Z_x - Z_x Q_L Z_y) W_L
  = W_L^\dagger\bigl([Z_y, P_L][P_L, Z_x] - [Z_x, P_L][P_L, Z_y]\bigr) W_L,
\]
so $\|[U_L, V_L]\|_{\op} \le 2 c^2 \le \frac{8\pi^2\Lambda_1^2}{L^2}$ and hence
\[
  \|[\widetilde U_L, \widetilde V_L]\|_{\op}
  \;\le\; \|[U_L, V_L]\|_{\op} + 2\|\widetilde U_L - U_L\|_{\op} + 2\|\widetilde V_L - V_L\|_{\op}
  \;\le\; \frac{24\pi^2\Lambda_1^2}{L^2}.
\]
Since $D_L = \nu_L L^2$ and $L \ge K_2\sqrt{\nu_L}\,\Lambda_1^2 = 768\pi^2\sqrt{\nu_L}\,\Lambda_1^2$,
\[
  \|[\widetilde U_L, \widetilde V_L]\|_F
  \;\le\; \sqrt{D_L}\,\|[\widetilde U_L, \widetilde V_L]\|_{\op}
  \;\le\; \frac{24\pi^2\sqrt{\nu_L}\,\Lambda_1^2}{L} \;\le\; \frac{1}{32}.
\]
Proposition~\ref{prop:bott-loring} therefore certifies $H_{\mathrm{Lor}}(\widetilde U_L, \widetilde V_L)^2 \ge \frac{1}{2} I_{2 D_L}$ and $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{\mathrm{Lor}}(\widetilde U_L, \widetilde V_L)) = D_L + C$.

\medskip
\noindent\textbf{Step 2: Homotopy from $H_{\mathrm{Lor}}(\widetilde U_L, \widetilde V_L)$ to the compressed bubble $H_L^{(f_{a, r})}$.}
For any $f : \mathbb{T}^2 \to S^2$, let $H_L^{(f)} := \mathcal{W}_L^\dagger M_{\sigma\cdot f} \mathcal{W}_L$ on $\mathbb{C}^2 \otimes \mathbb{C}^{D_L}$ where $M_{\sigma\cdot f}$ acts on site $x \in \Lambda_L$ by $(\sigma\cdot f(x/L)) \otimes I_M$. By~\eqref{eq:schur-defect} with $d_{\mathbb{T}^2}(x/L, y/L) = d_{\Lambda_L}(x, y)/L$ and $S_{W_L} = \Lambda_1/L$, every $L_{\mathrm{Lip}}$-Lipschitz $f : \mathbb{T}^2 \to S^2$ obeys
\begin{equation}\label{eq:chern-delta}
  \delta_{W_L}(f) \;\le\; \frac{L_{\mathrm{Lip}}^2\,\Lambda_1^2}{L^2}.
\end{equation}
For any integer $n \ge 1$, telescoping gives
\[
  W_L^\dagger Z_x^n W_L - U_L^n = \sum_{j=1}^{n-1} W_L^\dagger Z_x^{n-j} Q_L Z_x W_L U_L^{j-1},
\]
and since $\|Q_L Z_x W_L\|_{\op} \le c \le \frac{2\pi\Lambda_1}{L}$ and $\|U_L\|_{\op} \le 1$, we obtain $\|W_L^\dagger Z_x^n W_L - \widetilde U_L^n\|_{\op} \le n(\frac{2\pi\Lambda_1}{L} + \frac{4\pi^2\Lambda_1^2}{L^2})$; taking adjoints yields the identical bound $\|W_L^\dagger Z_x^{-n} W_L - \widetilde U_L^{-n}\|_{\op} \le n(\frac{2\pi\Lambda_1}{L} + \frac{4\pi^2\Lambda_1^2}{L^2})$ for negative powers. Hence every $\varphi \in C^2(\mathbb{T})$ obeys $\|W_L^\dagger \varphi(Z_x) W_L - \varphi(\widetilde U_L)\|_{\op} \le \|\varphi\|_{\mathcal{A}_1}(\frac{2\pi\Lambda_1}{L} + \frac{4\pi^2\Lambda_1^2}{L^2})$. Similarly, $W_L^\dagger h_{\mathrm{L}}(Z_x) Z_y W_L - (W_L^\dagger h_{\mathrm{L}}(Z_x) W_L) V_L = W_L^\dagger h_{\mathrm{L}}(Z_x) Q_L Z_y W_L$ has norm $\le \frac{1}{2} c \le \frac{\pi\Lambda_1}{L}$, and $\|(W_L^\dagger h_{\mathrm{L}}(Z_x) W_L)(V_L - \widetilde V_L)\|_{\op} \le \frac{1}{2}\cdot\frac{4\pi^2\Lambda_1^2}{L^2}$. Combining the four blocks of $H_L^{(f_{\mathrm{lor}})} - H_{\mathrm{Lor}}(\widetilde U_L, \widetilde V_L)$ with the analytic bounds~\eqref{eq:loring-a1} ($\|f_1\|_{\mathcal{A}_1} < 9$, $\|g_{\mathrm{L}}\|_{\mathcal{A}_1}, \|h_{\mathrm{L}}\|_{\mathcal{A}_1} < 6$) and $L \ge 500\Lambda_1$ yields
\[
  \bigl\|H_L^{(f_{\mathrm{lor}})} - H_{\mathrm{Lor}}(\widetilde U_L, \widetilde V_L)\bigr\|_{\op}
  \;\le\; \frac{2\pi\Lambda_1}{L}\bigl(2\cdot 9 + 4\cdot 6 + 1\bigr) + \frac{4\pi^2\Lambda_1^2}{L^2}\bigl(2\cdot 9 + 4\cdot 6 + 1\bigr)
  \;<\; 0.548 \;<\; \frac{1}{\sqrt{2}}.
\]
Since $H_{\mathrm{Lor}}(\widetilde U_L, \widetilde V_L)^2 \ge \frac{1}{2} I_{2 D_L}$, linear interpolation to $H_L^{(f_{\mathrm{lor}})}$ stays invertible and preserves $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_L^{(f_{\mathrm{lor}})}) = D_L + C$. Along the homotopy of Lemma~\ref{lem:c3-bubble}(3) from $f_{\mathrm{lor}}$ to $f_{a, r}$ ($r \in (\frac{2\Lambda_1}{L}, r_0]$),~\eqref{eq:chern-delta} gives $\delta_{W_L}(f_s) \le \max(\frac{33.33^2 \Lambda_1^2}{L^2}, \frac{4\Lambda_1^2}{L^2 r^2}) < 1$ since $L \ge 500\Lambda_1$. Replacing $f_{a, r}$ by $\tilde f_{a, r} := \sgn(C)\,f_{a, r}$ (which negates $H_L^{(f_{a, r})}$ and preserves $s_{a, r}$) yields
\[
  \operatorname{rank}\mathbf{1}_{(0, \infty)}\bigl(H_L^{(\tilde f_{a, r})}\bigr) \;=\; D_L + |C|
  \qquad \forall a \in \mathbb{T}^2,\; r \in \left(\frac{2\Lambda_1}{L},\, R\right]
\]
(noting $\frac{2\Lambda_1}{L} \le \frac{2}{500} = 0.004 < R = 0.0317$).

\medskip
\noindent\textbf{Step 3: Exact site-resolved Husimi transport and scale integration.}
Fix any orthonormal basis $\{w_1, \dots, w_{D_L}\}$ of $\Ran(P_L)$, set $u_i := \langle w_i, Z_x w_i\rangle$, $v_i := \langle w_i, Z_y w_i\rangle$, choose polar directions $\hat u_i = e^{2\pi i \hat x_{i,1}}$, $\hat v_i = e^{2\pi i \hat x_{i,2}}$ (taking $1$ if zero), and set $p_i := \tilde f_{a, r}(\hat x_i) \in S^2$. Here $d\mu_i(\hat x) := \sum_{x \in \Lambda_L} \|w_i(x)\|_{\mathbb{C}^M}^2 \delta_{x/L}$ is an exact probability measure on $\mathbb{T}^2$ with zero Gaussian smearing loss:
\begin{align*}
  a_i &:= \sum_{x \in \Lambda_L} |e^{2\pi i x_1/L} - \hat u_i|^2 \|w_i(x)\|^2 = 2(1 - |u_i|) \in [0, 2], \\
  b_i &:= \sum_{x \in \Lambda_L} |e^{2\pi i x_2/L} - \hat v_i|^2 \|w_i(x)\|^2 = 2(1 - |v_i|) \in [0, 2].
\end{align*}
Define the integrated fourth-moment functional
\[
  \mathcal{I}_L := \int_{2\Lambda_1/L}^R \frac{dr}{r}\iint_{\mathbb{T}^2} da \sum_{i=1}^{D_L} \sum_{x \in \Lambda_L} s_{a, r}(x/L, \hat x_i)^2\,\|w_i(x)\|_{\mathbb{C}^M}^2.
\]
Integrating Proposition~\ref{prop:multi-channel} with $\mathcal{K} = \mathbb{C}^M$, surplus $|C|$, and $\bar\delta_L(r) := \frac{4\Lambda_1^2}{L^2 r^2}$ gives
\[
  \mathcal{I}_L \;\ge\; |C|\int_{2\Lambda_1/L}^R \left(\frac{1}{4} - \psi(\bar\delta_L(r))\right)\frac{dr}{r}
  \;>\; \frac{|C|}{4}\ln\frac{R L}{2\Lambda_1} - \frac{|C| J}{4}.
\]
Conversely, Lemma~\ref{lem:c3-bubble}(2), Jensen's inequality for concave $g$, subadditivity $g(a_i + b_i) \le g(a_i) + g(b_i)$, and $g(2(1 - r)) \le 1 - r^2$ for all $r \in [0, 1]$ yield
\[
  \mathcal{I}_L \;\le\; \frac{1}{8\pi}\sum_{i=1}^{D_L} \bigl(g(a_i) + g(b_i)\bigr)
  \;\le\; \frac{1}{8\pi}\sum_{i=1}^{D_L} \bigl(2 - |u_i|^2 - |v_i|^2\bigr)
  \;=\; \frac{\pi}{2}\,\frac{\mathcal{S}_L(\{w_i\})}{L^2}.
\]
Comparing both bounds and multiplying by $\frac{2}{\pi}$ proves~\eqref{eq:chern-spread-lb}. Since $\mathcal{S}_L \ge 0$,~\eqref{eq:chern-all-L} follows immediately when $L < L_0$.

\medskip
\noindent\textbf{Step 4: Asymptotic sharpness on the QWZ model~\eqref{eq:qwz-ub}.}
By taking $|C|$ decoupled copies (and applying entrywise complex conjugation $H_L \mapsto \overline{H_L}$, which conjugates $P_L$ and flips $\Bott(P_L) \mapsto -\Bott(P_L)$ without changing $\Lambda_1$ or $\mathcal{S}_L$), it suffices to treat the single-copy QWZ model~\cite{QiWuZhang2006} on $\ell^2(\Lambda_L; \mathbb{C}^2)$ with nearest-neighbor hoppings $T_x = \frac{1}{2}(\sigma_3 + i\sigma_1)$, $T_y = \frac{1}{2}(\sigma_3 + i\sigma_2)$, and mass $m = -1$. Its Bloch Hamiltonian at quasimomentum $k \in \Omega_L := \frac{2\pi}{L}\Lambda_L$ is $h_{\mathrm{QWZ}}(k) = d(k)\cdot\sigma$ with $d(k) = (\sin k_x, \sin k_y, \cos k_x + \cos k_y - 1)$ and $|d(k)|^2 = 1 + 2(1 - \cos k_x)(1 - \cos k_y) \ge 1$.
\begin{itemize}[nosep,leftmargin=1.6em]
  \item \emph{Uniform locality:} The lower-band Bloch projector $P(k) = \frac{1}{2}(I_2 - \hat d(k)\cdot\sigma)$ ($\hat d := d/|d|$) extends holomorphically to a strip $|\operatorname{Im} k_x|, |\operatorname{Im} k_y| < \delta_0$, so its infinite-lattice Fourier coefficients decay exponentially: $\|\widehat P(z)\|_{\op} \le C_0 e^{-\delta_0 |z|}$ ($z \in \mathbb{Z}^2$). On $\Lambda_L$, $P_L(x, y) = \sum_{n \in \mathbb{Z}^2} \widehat P(x - y + L n)$, yielding $\sup_{L \ge 2}\Lambda_1(P_L) < \infty$.
  \item \emph{Finite-volume Bott index $\Bott(P_L) = -1$ for large $L$:} In the orthonormal Bloch basis $\{\psi_k\}_{k \in \Omega_L}$ ($\psi_k(x) := L^{-1} e^{i k\cdot x} u(k)$ for any unit lower-band choice $u(k)$), the compressed position operators $P_L Z_x P_L$ and $P_L Z_y P_L$ act as weighted shifts $\langle \psi_{k + \Delta e_\alpha}, P_L Z_\alpha P_L \psi_k\rangle = \langle u(k + \Delta e_\alpha), u(k)\rangle$ ($\Delta := \frac{2\pi}{L}$). Since $|\langle u(k + \Delta e_\alpha), u(k)\rangle|^2 = \Tr(P(k + \Delta e_\alpha) P(k)) = 1 - O(L^{-2})$, for all sufficiently large $L$ the weights are strictly nonzero and the polar unitaries $\widetilde U_L, \widetilde V_L$ replace each weight by its unit phase. Hence $\widetilde U_L \widetilde V_L \widetilde U_L^\dagger \widetilde V_L^\dagger$ is diagonal in $\{\psi_k\}$, and its eigenvalue at $k + \Delta e_1 + \Delta e_2$ equals the gauge-invariant oriented plaquette holonomy
  \[
    \lambda_k = \frac{\Tr\bigl(P(k) P(k + \Delta e_1) P(k + \Delta e_1 + \Delta e_2) P(k + \Delta e_2)\bigr)}{|\text{numerator}|}.
  \]
  Taylor expansion around $k$ gives $\arg(\lambda_k) = -i\Delta^2\Tr(P(k)[\partial_{k_x} P(k), \partial_{k_y} P(k)]) + O(L^{-3})$ uniformly in $k$. Summing over $k \in \Omega_L$ (reindexing $k + \Delta e_1 + \Delta e_2 \mapsto k$) and dividing by $2\pi$ yields, over the $2\pi$-periodic Brillouin torus $\mathbb{T}^2_{2\pi} := [-\pi, \pi]^2$,
  \[
    \Bott(P_L) = \frac{1}{2\pi i}\iint_{\mathbb{T}^2_{2\pi}} \Tr\bigl(P[\partial_{k_x} P, \partial_{k_y} P]\bigr)\,dk + O(L^{-1})
    = -\frac{1}{4\pi}\iint_{\mathbb{T}^2_{2\pi}} \hat d\cdot(\partial_{k_x}\hat d \times \partial_{k_y}\hat d)\,dk + O(L^{-1}).
  \]
  Near the unique preimage $(0, 0)$ of the north pole $(0, 0, 1)$, $\hat d(k) = (k_x, k_y, 1) + O(|k|^2)$ has Jacobian $+1$, so $\deg(\hat d) = +1$ and therefore $\Bott(P_L) = -1$ for all sufficiently large $L$.
  \item \emph{South-pole vortex Wannier upper bound:} For $k \in \Omega_L \setminus \{(0, 0)\}$, choose the south-pole section
  \[
    u_-(k) := \frac{1}{\sqrt{2|d(k)|(|d(k)| - d_3(k))}}\begin{pmatrix} |d(k)| - d_3(k) \\ -d_1(k) - i d_2(k) \end{pmatrix},
  \]
  and set $u_-(0, 0) := (0, 1)^\top$ (an exact $-1$ eigenstate of $h_{\mathrm{QWZ}}(0, 0) = \sigma_3$). Representing $\Omega_L$ by centered momenta $k \in (-\pi, \pi]^2$, $u_-$ is smooth away from $k = 0$ with $\|\nabla u_-(k)\|^2 = |k|^{-2} + O(1)$ and $\|\nabla^2 u_-(k)\| \lesssim |k|^{-2}$. The discrete Wannier functions
  \[
    w_R(x) := \frac{1}{L^2}\sum_{k \in \Omega_L} e^{i k\cdot(x - R)}\,u_-(k) \qquad (R \in \Lambda_L)
  \]
  form an exact orthonormal basis of $\Ran(P_L)$ ($\langle w_R, w_{R'}\rangle = \frac{1}{L^2}\sum_k e^{i k\cdot(R - R')} = \delta_{R, R'}$). With inner product linear in the second argument, Parseval in $k$ gives $\langle w_R, Z_x w_R\rangle = \frac{e^{2\pi i R_1/L}}{L^2}\sum_{k \in \Omega_L} \langle u_-(k + \Delta e_1), u_-(k)\rangle$. Using $1 - |z|^2 \le 2(1 - \operatorname{Re}(e^{-i\alpha} z))$ and $\|u_-(k + \Delta e_\alpha) - u_-(k)\|^2 = 2 - 2\operatorname{Re}\langle u_-(k + \Delta e_\alpha), u_-(k)\rangle$ yields
  \[
    \frac{\mathcal{S}_L(\{w_R\})}{L^2}
    \;\le\; \frac{1}{(2\pi)^2}\sum_{k \in \Omega_L} \Bigl(\bigl\|u_-(k + \Delta e_1) - u_-(k)\bigr\|^2 + \bigl\|u_-(k + \Delta e_2) - u_-(k)\bigr\|^2\Bigr).
  \]
  The $O(1)$ grid points with $|k| \le 2\Delta$ contribute $O(1)$. For $|k| > 2\Delta$, Taylor expansion with $\|\nabla^2 u_-\| \lesssim |k|^{-2}$ gives $\|u_-(k + \Delta e_\alpha) - u_-(k)\|^2 = \Delta^2\|\partial_{k_\alpha} u_-(k)\|^2 + O(\Delta^3|k|^{-3} + \Delta^4|k|^{-4})$; summing the remainders over $|k| > 2\Delta$ gives $O(1)$, and comparing the Riemann sum of $\Delta^2 |k|^{-2}$ to $\frac{1}{(2\pi)^2}\iint_{2\Delta \le |k| \le \pi} |k|^{-2}\,dk = \frac{1}{2\pi}\ln L + O(1)$ (with $O(1)$ Riemann-sum error) proves~\eqref{eq:qwz-ub}. \qedhere
\end{itemize}
\end{proof}

\section{Proof of Theorem~\ref{thm:rep-indep-bott}: Representation-Independent Quantitative Bott Law}\label{sec:rep-indep}

Let $U, V \in U(D)$ ($D \ge 2$) be arbitrary unitaries with $\varepsilon := \|[U, V]\|_{\op}$, $\|[U, V]\|_F \le \frac{1}{32}$, and $\Bott(U, V) = k \ne 0$.

\begin{proof}[Proof of Theorem~\ref{thm:rep-indep-bott}(1)--(2) and~\eqref{eq:rep-indep-asymp}]
\textbf{Part (1).} Write the eigenvalues of $W := U V U^\dagger V^\dagger$ as $e^{i\gamma_1}, \dots, e^{i\gamma_D}$ ($\gamma_r \in (-\pi, \pi)$). Since $|e^{i\gamma_r} - 1| = 2\sin(|\gamma_r|/2) \le \|W - I_D\|_{\op} = \varepsilon$, $|\gamma_r| \le 2\arcsin(\varepsilon/2)$ for every $r$, so $2\pi |k| = |\sum_{r=1}^D \gamma_r| \le 2 D\arcsin(\varepsilon/2)$, yielding $\varepsilon \ge 2\sin(\frac{\pi |k|}{D}) \ge \frac{4|k|}{D}$.

\medskip
\noindent\textbf{Part (2): Exact smoothed joint spectral dilation.}
Fix a width $\sigma \in (0, \frac{1}{8}]$ (set $\sigma := \sqrt{\varepsilon}$ below, requiring $\varepsilon_0 \le \frac{1}{64}$). Let $h_\sigma(t) := (2\pi\sigma^2)^{-1/4} e^{-t^2/(4\sigma^2)}$ on $\mathbb{R}$ ($\int_{\mathbb{R}} h_\sigma^2 = 1$), and define the positive $1$-periodic square-root wrapped Gaussian
\[
  g_\sigma(t) := \left(\sum_{m \in \mathbb{Z}} h_\sigma(t + m)^2\right)^{1/2} \qquad (t \in \mathbb{T} = \mathbb{R}/\mathbb{Z}).
\]
Then $\int_{\mathbb{T}} g_\sigma(t)^2\,dt = 1$ and $c_1(\sigma) := \int_{\mathbb{T}} e^{-2\pi i t} g_\sigma(t)^2\,dt = e^{-2\pi^2\sigma^2}$ are exact. Minkowski's inequality in $\ell^2(\mathbb{Z})$ gives, for every $\Delta \in [-\frac{1}{2}, \frac{1}{2}]$,
\begin{equation}\label{eq:gsig-diff}
  \int_{\mathbb{T}} \bigl(g_\sigma(t) - g_\sigma(t + \Delta)\bigr)^2\,dt
  \;\le\; \int_{\mathbb{R}} \bigl(h_\sigma(t) - h_\sigma(t + \Delta)\bigr)^2\,dt
  = 2\bigl(1 - e^{-\frac{\Delta^2}{8\sigma^2}}\bigr) \;\le\; \frac{\Delta^2}{4\sigma^2},
\end{equation}
and differentiating $\Delta \to 0$ gives $\|g_\sigma'\|_{L^2(\mathbb{T})} \le \frac{1}{2\sigma}$, so Parseval gives $\sum_{n \in \mathbb{Z}} n^2 |\hat g_\sigma(n)|^2 = \frac{\|g_\sigma'\|_{L^2}^2}{4\pi^2} \le \frac{1}{16\pi^2\sigma^2}$. Setting $H_x := g_\sigma(U e^{-2\pi i x})$ and $G_y := g_\sigma(V e^{-2\pi i y})$, define $W_\sigma : \mathbb{C}^D \to L^2(\mathbb{T}^2, dx\,dy; \mathbb{C}^D)$ by $(W_\sigma \psi)(x, y) := H_x G_y \psi$. Integrating over $x \in \mathbb{T}$ first ($\int H_x^2\,dx = I_D$) and then $y \in \mathbb{T}$ ($\int G_y^2\,dy = I_D$) shows $W_\sigma^\dagger W_\sigma = I_D$ identically.

\medskip
\noindent\textbf{Step 2a: Toeplitz defect bound.}
Let $f : \mathbb{T}^2 \to S^2$ be $L$-Lipschitz with $M_1(f) < \infty$. For any unit $\xi \in \mathbb{C}^2 \otimes \mathbb{C}^D$, set $\widetilde F := \int_{\mathbb{T}} G_{y'}(\sigma\cdot f(U, y')) G_{y'}\,dy'$. Then $\|(I - \mathcal{P}_{W_\sigma}) F \mathcal{W}_\sigma \xi\|_{L^2} \le \|F \mathcal{W}_\sigma \xi - \mathcal{W}_\sigma \widetilde F \xi\|_{L^2}$, and we split $(F \mathcal{W}_\sigma \xi - \mathcal{W}_\sigma \widetilde F \xi)(x, y) = \mathrm{I}(x, y) + \mathrm{II}(x, y)$ with $\mathrm{I}(x, y) := (\sigma\cdot(f(x, y) - f(U, y))) H_x G_y \xi$ and $\mathrm{II}(x, y) := H_x((\sigma\cdot f(U, y)) G_y - G_y \widetilde F)\xi$.
\begin{itemize}[nosep,leftmargin=1.6em]
  \item \emph{Term $\mathrm{I}$:} Since $f(x, y) - f(U, y)$ commutes with $H_x$ and $\int_{\mathbb{T}} d_{\mathbb{T}}(x, \theta)^2 g_\sigma(x - \theta)^2\,dx \le \int_{\mathbb{R}} t^2 h_\sigma(t)^2\,dt = \sigma^2$, integrating $x$ then $y$ gives $\|\mathrm{I}\|_{L^2} \le L\sigma$.
  \item \emph{Term $\mathrm{II}$:} Integrating out $x$ ($\int H_x^2\,dx = I_D$) and inserting $I_D = \int G_{y'}^2\,dy'$ decomposes $(\sigma\cdot f(U, y)) G_y - G_y \widetilde F = T_1(y) + T_2(y) + T_3(y)$ with
  \begin{align*}
    T_1(y) &:= \bigl[\sigma\cdot f(U, y),\, G_y\bigr], \qquad
    T_2(y) := G_y \int_{\mathbb{T}} \bigl[\sigma\cdot f(U, y),\, G_{y'}\bigr] G_{y'}\,dy', \\
    T_3(y) &:= \int_{\mathbb{T}} G_y G_{y'}\bigl(\sigma\cdot(f(U, y) - f(U, y'))\bigr) G_{y'}\,dy'.
  \end{align*}
  For any complex vector $z \in \mathbb{C}^3$, $\|\sigma\cdot z\|_{\op} \le \|\sigma\cdot z\|_F = \sqrt{2}\|z\|_2$. Expanding $f(U, y) = \sum_{m \in \mathbb{Z}} \hat f_m(y) U^m$, applying Minkowski's inequality in $m$, and applying Parseval in $y$ for each fixed $m$ (using $\|[U^m, V^n]\|_{\op} \le |m|\,|n|\,\varepsilon$ and $\sum_n n^2 |\hat g_\sigma(n)|^2 \le \frac{1}{16\pi^2\sigma^2}$) yields
  \[
    \|T_1\xi\|_{L^2}
    \;\le\; \sum_{m \in \mathbb{Z}} \sqrt{2}\sup_y\|\hat f_m(y)\|_2 \left(\int_{\mathbb{T}} \|[U^m, G_y]\xi\|^2\,dy\right)^{1/2}
    \;\le\; \frac{\sqrt{2}}{4\pi}\frac{M_1(f)\,\varepsilon}{\sigma}
    \;\le\; \frac{M_1(f)\,\varepsilon}{2\sigma}.
  \]
  For $T_2(y)$, set $C_m := \int_{\mathbb{T}} [U^m, G_{y'}] G_{y'}\,dy'$. For any unit $\phi, \psi \in \mathbb{C}^D$, Cauchy--Schwarz in $y'$, $[U^m, G_{y'}]^\dagger = -[U^{-m}, G_{y'}]$, and Parseval give
  \[
    |\langle \phi, C_m\psi\rangle|
    \;\le\; \left(\int_{\mathbb{T}} \|[U^{-m}, G_{y'}]\phi\|^2\,dy'\right)^{1/2}\left(\int_{\mathbb{T}} \|G_{y'}\psi\|^2\,dy'\right)^{1/2}
    \;\le\; \frac{|m|\varepsilon}{4\pi\sigma}.
  \]
  Applying Minkowski in $m$ to $T_2(y)\xi = G_y \sum_m (\sigma\cdot\hat f_m(y)) C_m\xi$ using $\|\sigma\cdot \hat f_m(y)\|_{\op} \le \sqrt{2}\|\hat f_m(y)\|_2$ and $\int \|G_y C_m\xi\|^2\,dy = \|C_m\xi\|^2$ yields $\|T_2\xi\|_{L^2} \le \frac{\sqrt{2}}{4\pi}\frac{M_1(f)\varepsilon}{\sigma} \le \frac{M_1(f)\varepsilon}{2\sigma}$.

  For $T_3(y)$, when $\sigma \le \frac{1}{8}$ the two nearest Gaussian images plus rapidly decaying outer images ($e^{-1/(2\sigma^2)} \le e^{-32}$) give $g_\sigma(t)^2 \le \frac{2.01}{\sqrt{2\pi}\sigma} e^{-d_{\mathbb{T}}(t, 0)^2/(2\sigma^2)}$, whence $k(y, y') := \|G_y G_{y'}\|_{\op} \le \frac{2.01}{\sqrt{2\pi}\sigma} e^{-d_{\mathbb{T}}(y, y')^2/(8\sigma^2)}$ and $I_1 := \sup_y \int_{\mathbb{T}} d_{\mathbb{T}}(y, y') k(y, y')\,dy' \le \frac{8(2.01)}{\sqrt{2\pi}}\sigma < 6.42\sigma < 7\sigma$. Cauchy--Schwarz in $y'$ with symmetric weight $d_{\mathbb{T}}(y, y') k(y, y')$ and integration over $y$ give $\|T_3\xi\|_{L^2} \le L I_1 \le 7 L\sigma$.
\end{itemize}
Combining $\mathrm{I}$ and $T_1, T_2, T_3$ proves
\begin{equation}\label{eq:dilation-defect}
  \delta_{W_\sigma}(f) \;\le\; \left(8 L\sigma + M_1(f)\frac{\varepsilon}{\sigma}\right)^2.
\end{equation}
At $\sigma := \sqrt{\varepsilon}$, Lemma~\ref{lem:c3-bubble}(1),(4) gives $\delta_{W_\sigma}(f_{a, r}) \le \frac{K_{\mathrm{dil}}\varepsilon}{r^2}$ with $K_{\mathrm{dil}} := (16 + C_{\mathrm{W}})^2$.

\medskip
\noindent\textbf{Step 2b: Index transfer $H_{\mathrm{Lor}}(U, V) \to H_{W_\sigma}^{(f_{\mathrm{lor}})} \to H_{W_\sigma}^{(f_{a, r})}$.}
For any $\varphi \in C^2(\mathbb{T})$, $T_\varphi = \int_{\mathbb{T}} G_y (\varphi * g_\sigma^2)(U) G_y\,dy$ obeys $\|(\varphi * g_\sigma^2)(U) - \varphi(U)\|_{\op} \le \frac{1}{2}\|\varphi''\|_\infty \sigma^2$ and $\|\int G_y [(\varphi * g_\sigma^2)(U), G_y]\,dy\|_{\op} \le \frac{\|\varphi\|_{\mathcal{A}_1}\varepsilon}{4\pi\sigma}$. Similarly, setting $A := (h_{\mathrm{L}} * g_\sigma^2)(U)$, we have the exact identity
\[
  T_{h_{\mathrm{L}}(x) e^{2\pi i y}}
  = \int_{\mathbb{T}} e^{2\pi i y} G_y A G_y\,dy
  = c_1(\sigma) A V + \int_{\mathbb{T}} e^{2\pi i y} [G_y, A] G_y\,dy,
\]
which differs from $h_{\mathrm{L}}(U) V$ in operator norm by $O(\sigma^2 + \varepsilon/\sigma) = O(\sqrt{\varepsilon})$. Choosing an absolute constant $\varepsilon_0 \in (0, \frac{1}{64}]$ small enough that $\|H_{W_\sigma}^{(f_{\mathrm{lor}})} - H_{\mathrm{Lor}}(U, V)\|_{\op} < \frac{1}{\sqrt{2}}$, $(8\cdot 33.33 + M_{\mathrm{hom}})^2 \varepsilon_0 < 1$, and $K_{\mathrm{dil}}\varepsilon_0 < R^2$, Proposition~\ref{prop:bott-loring} and Lemma~\ref{lem:c3-bubble}(3) with~\eqref{eq:dilation-defect} ensure that $\tilde f_{a, r} := \sgn(k) f_{a, r}$ obeys $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{W_\sigma}^{(\tilde f_{a, r})}) = D + |k|$ for all $a \in \mathbb{T}^2$ and $r \in (\sqrt{K_{\mathrm{dil}}\varepsilon}, R]$.

\medskip
\noindent\textbf{Step 2c: Commutator-energy Husimi bound and scale integration.}
Fix any orthonormal basis $\{w_1, \dots, w_D\}$ of $\mathbb{C}^D$ with $u_j := \langle w_j, U w_j\rangle$, $v_j := \langle w_j, V w_j\rangle$, polar directions $\hat u_j, \hat v_j$ (taking $1$ if zero), and $p_j := \tilde f_{a, r}(\hat x_j)$. Define the integrated fourth-moment functional
\[
  \mathcal{I}_\sigma := \int_{\sqrt{K_{\mathrm{dil}}\varepsilon}}^R \frac{dr}{r}\iint_{\mathbb{T}^2} da \sum_{j=1}^D \iint_{\mathbb{T}^2} s_{a, r}((x, y), \hat x_j)^2\,\|H_x G_y w_j\|^2\,dx\,dy.
\]
Integrating Proposition~\ref{prop:multi-channel} with $\mathcal{K} = \mathbb{C}^D$, surplus $|k|$, and $\bar\delta(r) := \frac{K_{\mathrm{dil}}\varepsilon}{r^2}$ gives
\begin{equation}\label{eq:rep-lhs}
  \mathcal{I}_\sigma \;\ge\; \frac{|k|}{8}\ln\frac{R^2}{K_{\mathrm{dil}}\varepsilon} - \frac{|k| J}{4}.
\end{equation}
For the probability measure $d\mu_j(x, y) := \|H_x G_y w_j\|^2\,dx\,dy$:
\begin{itemize}[nosep,leftmargin=1.6em]
  \item Integrating $x$ first ($\int H_x^2\,dx = I_D$) gives $b_j := \iint |e^{2\pi i y} - \hat v_j|^2\,d\mu_j = c_1(\sigma)\cdot 2(1 - |v_j|) + 2(1 - c_1(\sigma))$, whence $g(b_j) \le (1 - |v_j|^2) + 4\pi^2\sigma^2$.
  \item For each fixed $y$, setting $\psi_y := G_y w_j$ and integrating over $x \in \mathbb{T}$ yields $\int_{\mathbb{T}} |e^{2\pi i x} - \hat u_j|^2 \|H_x \psi_y\|^2\,dx = c_1(\sigma)\|(U - \hat u_j)\psi_y\|^2 + 2(1 - c_1(\sigma))\|\psi_y\|^2$. Writing $(U - \hat u_j) G_y w_j = G_y(U - \hat u_j) w_j + [U, G_y] w_j$, applying $\|p + q\|^2 \le (1 + \eta)\|p\|^2 + (1 + \eta^{-1})\|q\|^2$ ($\eta > 0$), and integrating over $y$ gives
  \[
    a_j := \iint_{\mathbb{T}^2} |e^{2\pi i x} - \hat u_j|^2\,d\mu_j
    \;\le\; (1 + \eta)\cdot 2(1 - |u_j|) + (1 + \eta^{-1})\int_{\mathbb{T}} \|[U, G_y] w_j\|^2\,dy + 4\pi^2\sigma^2,
  \]
  and $g((1+\eta)x + z) \le (1+\eta)g(x) + z$ yields $g(a_j) \le (1 + \eta)(1 - |u_j|^2) + (1 + \eta^{-1})\int_{\mathbb{T}} \|[U, G_y] w_j\|^2\,dy + 4\pi^2\sigma^2$.
\end{itemize}
In the eigenbasis of $V = \operatorname{diag}(e^{2\pi i\phi_1}, \dots, e^{2\pi i\phi_D})$,~\eqref{eq:gsig-diff} and~\eqref{eq:delta-fro} yield
\begin{equation}\label{eq:comm-fro-int}
  \sum_{j=1}^D \int_{\mathbb{T}} \|[U, G_y] w_j\|^2\,dy
  = \int_{\mathbb{T}} \|[U, G_y]\|_F^2\,dy
  \;\le\; \frac{\|[U, V]\|_F^2}{64\sigma^2}.
\end{equation}
Set $S := \sum_{j=1}^D (2 - |u_j|^2 - |v_j|^2)$ and $E_0 := \frac{\|[U, V]\|_F^2}{64\varepsilon}$ (at $\sigma = \sqrt{\varepsilon}$). By Lemma~\ref{lem:c3-bubble}(2), Jensen, and subadditivity,
\[
  8\pi\,\mathcal{I}_\sigma \;\le\; \sum_{j=1}^D \bigl(g(a_j) + g(b_j)\bigr)
  \;\le\; (1 + \eta) S + (1 + \eta^{-1}) E_0 + 8\pi^2 D\varepsilon.
\]
Combining with~\eqref{eq:rep-lhs} ($8\pi\,\mathcal{I}_\sigma \ge \pi|k|\ln(1/\varepsilon) - C_1 |k|$, $C_1 := \pi\ln(K_{\mathrm{dil}}/R^2) + 2\pi J$) and minimizing over $\eta > 0$ proves~\eqref{eq:rep-indep-main}.

\medskip
\noindent\textbf{Proof of~\eqref{eq:rep-indep-asymp}:} Write $\varepsilon_N := \|[U_N, V_N]\|_{\op}$. By Part~(1), $4|k_N| \le N\varepsilon_N$, so $N\varepsilon_N = o(|k_N|\ln(1/\varepsilon_N))$ forces $\ln(1/\varepsilon_N) \to \infty$, hence $\varepsilon_N \to 0$, $E_0 \le \frac{N\varepsilon_N}{64} = o(|k_N|\ln(1/\varepsilon_N))$, and $8\pi^2 N\varepsilon_N = o(|k_N|\ln(1/\varepsilon_N))$. Dividing~\eqref{eq:rep-indep-main} by $|k_N|\ln(1/\varepsilon_N)$ and taking $\liminf_{N \to \infty}$ yields~\eqref{eq:rep-indep-asymp}.
\end{proof}

To establish the stronger fixed-index universality~\eqref{eq:rep-indep-fixedk} when $\varepsilon_N = O(N^{-1 + o(1)})$ (where $N\varepsilon_N$ may exceed $\ln N$), we pair the smoothed dilation $W_\sigma$ with a scale-truncated fourth-moment estimate that eliminates the $O(D\sigma^2)$ smearing penalty.

\begin{proposition}[Scale-Truncated Fourth-Moment Estimate and Proof of~\eqref{eq:rep-indep-fixedk}]\label{prop:scale-trunc}
Fix a nonzero integer $k \ne 0$, and let $U_N, V_N \in U(N)$ satisfy $\Bott(U_N, V_N) = k$ and $N\varepsilon_N = N^{o(1)}$ where $\varepsilon_N := \|[U_N, V_N]\|_{\op}$. Then $\liminf_{N \to \infty} S_{\mathrm{norm}}(U_N, V_N)/\ln N \ge \pi |k|$.
\end{proposition}
\begin{proof}
Set $B_N := \ln N + N\varepsilon_N = N^{o(1)}$ and introduce three vanishing scales
\[
  \sigma := \frac{B_N}{\sqrt{N}}, \qquad b := \frac{B_N^2}{\sqrt{N}}, \qquad r_* := \frac{B_N^4}{\sqrt{N}}.
\]
Since $\|[U_N, V_N]\|_F \le \sqrt{N}\varepsilon_N = N^{-1/2 + o(1)} \to 0$, for all sufficiently large $N$ we have $\|[U_N, V_N]\|_F \le \frac{1}{32}$, $\sigma \le \frac{1}{8}$, and $r_* < R$. By~\eqref{eq:dilation-defect} and Step~2b above, $\|H_{W_\sigma}^{(f_{\mathrm{lor}})} - H_{\mathrm{Lor}}(U_N, V_N)\|_{\op} = O(\sigma^2 + \varepsilon_N/\sigma) \to 0$, $\sup_s \delta_{W_\sigma}(f_s) \to 0$ on the fixed homotopy $f_{\mathrm{lor}} \to f_{(0, 0), r_0}$, and uniformly on $r \in [r_*, R]$,
\[
  \delta_{W_\sigma}(f_{a, r}) \;\le\; \left(\frac{16\sigma + C_{\mathrm{W}}\varepsilon_N/\sigma}{r_*}\right)^2
  \;\le\; \frac{(16 + C_{\mathrm{W}})^2}{B_N^6} \;=:\; \delta_N \;\longrightarrow\; 0.
\]
Hence $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{W_\sigma}^{(\tilde f_{a, r})}) = N + |k|$ for all $r \in [r_*, R]$. For each $N$, choose an orthonormal basis $\{w_1, \dots, w_N\}$ of $\mathbb{C}^N$ attaining $S_{\mathrm{norm}}(U_N, V_N)$ (which exists by compactness of $U(N)$), and define its associated polar centers $\hat x_j$ and Husimi measures $d\mu_j$ as in Step~2c. Integrating Proposition~\ref{prop:multi-channel} over $a \in \mathbb{T}^2$ and $r \in [r_*, R]$ against $\frac{dr}{r}$ gives, for the truncated functional $\mathcal{I}_{r_*, R} := \int_{r_*}^R \frac{dr}{r}\iint da \sum_j \iint s_{a, r}((x, y), \hat x_j)^2\,d\mu_j$,
\begin{equation}\label{eq:trunc-lhs}
  8\pi\,\mathcal{I}_{r_*, R} \;\ge\; 8\pi |k|\left(t(\delta_N) - \frac{1}{2}\right)^2 \ln\frac{R}{r_*}
  \;=\; \pi |k|\ln N - o(\ln N),
\end{equation}
because $t(\delta_N) \to 1$ and $\ln(R/r_*) = \frac{1}{2}\ln N - 4\ln B_N + \ln R = \frac{1}{2}\ln N - o(\ln N)$.

For the upper estimate on $\mathcal{I}_{r_*, R}$, let $I_{r_*, R}(x, y) := \int_{r_*}^R \frac{dr}{r}\iint_{\mathbb{T}^2} s_{a, r}(x, y)^2\,da$. First we prove the quartic bound $I_{r_*, R}(x, y) \le C_4 q(x, y)^2 / r_*^2$. Let $v \in [-\frac{1}{2}, \frac{1}{2}]^2$ represent $x - y \pmod{\mathbb{Z}^2}$, so $q(x, y) \ge 16|v|^2$. By the fundamental theorem of calculus along the segment $y + \tau v$ and Jensen's inequality, $s_{a, r}(x, y)^2 = \frac{1}{16}|f_{a, r}(x) - f_{a, r}(y)|^4 \le \frac{|v|^4}{16}\int_0^1 \|Df_{a, r}(y + \tau v)\|_{\op}^4\,d\tau$. Integrating over $a \in \mathbb{T}^2$ by translation invariance gives
\[
  \iint_{\mathbb{T}^2} s_{a, r}(x, y)^2\,da
  \;\le\; \frac{|v|^4}{16}\iint_{\mathbb{T}^2} \|Df_{0, r}(z)\|_{\op}^4\,dz
  \;\le\; \frac{|v|^4}{16}\!\left(\frac{16\pi}{3 r^2} + \frac{768\pi r^4}{\rho^6}\right)
  \;\le\; C'\frac{q(x, y)^2}{r^2},
\]
using $\|Df_{0, r}(z)\|_{\op} = \frac{2r}{r^2 + |z|^2}$ on $|z| \le \rho$ and $\le \frac{4r}{\rho^2}$ on $\rho < |z| < 2\rho$. Integrating $\int_{r_*}^R r^{-3}\,dr \le \frac{1}{2 r_*^2}$ yields $I_{r_*, R}(x, y) \le C_4 \frac{q(x, y)^2}{r_*^2}$.

Fix any $\eta \in (0, 1)$, write $q(x, y) = q_x + q_y$ ($q_\alpha := |e^{2\pi i x_\alpha} - e^{2\pi i y_\alpha}|^2$), and define the truncated coordinates $q_\alpha^\sharp := q_\alpha\,\mathbf{1}_{\{q_\alpha > b^2\}}$. We claim that for every $x, y \in \mathbb{T}^2$,
\begin{equation}\label{eq:trunc-kernel}
  8\pi\,I_{r_*, R}(x, y) \;\le\; (1 + \eta)\bigl(g(q_x^\sharp) + g(q_y^\sharp)\bigr) + \frac{32\pi C_4}{\eta^2}\frac{b^4}{r_*^2}.
\end{equation}
Indeed, if $\max(q_x, q_y) \le b^2/\eta$, then $q \le 2 b^2/\eta$ and the quartic bound yields the last term; otherwise without loss of generality $q_x > b^2/\eta > b^2$, so $q_x^\sharp = q_x$, and either $q_y > b^2$ (giving $8\pi I_{r_*, R} \le g(q_x + q_y) \le g(q_x^\sharp) + g(q_y^\sharp)$ by~\eqref{eq:torus-kernel}) or $q_y \le b^2 < \eta q_x$ (giving $8\pi I_{r_*, R} \le g((1 + \eta)q_x^\sharp) \le (1 + \eta)g(q_x^\sharp)$).

Next, for any $a, e \in \mathbb{C}$, setting $\gamma := \frac{\eta}{4 + \eta} \in (0, 1)$ (so $(1 - \gamma)^{-2} = (1 + \frac{\eta}{4})^2 \le 1 + \eta$) gives
\[
  |a + e|^2\,\mathbf{1}_{\{|a + e| > b\}} \;\le\; (1 + \eta)|a|^2 + \gamma^{-4}\frac{|e|^4}{b^2}
\]
(if $|e| \le \gamma|a + e|$, then $|a + e| \le (1 - \gamma)^{-1}|a|$; if $|e| > \gamma|a + e|$ and $|a + e| > b$, then $|a + e|^2 < \gamma^{-2}|e|^2 \cdot \frac{|e|^2}{\gamma^2 b^2}$). Note $\int_{\mathbb{T}} |e^{2\pi i x} - e^{2\pi i\theta}|^4 g_\sigma(x - \theta)^2\,dx \le (2\pi)^4\int_{\mathbb{R}} t^4 h_\sigma(t)^2\,dt = 3(2\pi)^4\sigma^4$. Expanding the $y$-marginal of $d\mu_j$ in the $V_N$-eigenbasis (with $a_r = e^{2\pi i\phi_r} - \hat v_j$, $e = e^{2\pi i y} - e^{2\pi i\phi_r}$) gives $\mathbb{E}_{\mu_j}[q_y^\sharp] \le (1 + \eta)\cdot 2(1 - |v_j|) + C_\eta'\frac{\sigma^4}{b^2}$. Expanding the $x$-marginal at fixed $y$ in the $U_N$-eigenbasis, applying $(U_N - \hat u_j) G_y w_j = G_y(U_N - \hat u_j) w_j + [U_N, G_y] w_j$ with Young's inequality, and integrating over $y$ gives
\[
  \mathbb{E}_{\mu_j}[q_x^\sharp]
  \;\le\; (1 + \eta)^2\cdot 2(1 - |u_j|) + (1 + \eta)(1 + \eta^{-1})\int_{\mathbb{T}} \|[U_N, G_y] w_j\|^2\,dy + C_\eta'\frac{\sigma^4}{b^2}.
\]
Applying~\eqref{eq:trunc-kernel}, Jensen for concave $g$, $g((1+\eta)^2 t + z) \le (1+\eta)^2 g(t) + z$, $g(2(1 - r)) \le 1 - r^2$, and~\eqref{eq:comm-fro-int}, and summing over $j = 1, \dots, N$ for our minimizing basis $\{w_j\}$ yields
\[
  8\pi\,\mathcal{I}_{r_*, R}
  \;\le\; (1 + \eta)^3 S_{\mathrm{norm}}(U_N, V_N) + C_\eta''\!\left(\frac{N\sigma^4}{b^2} + \frac{N\varepsilon_N^2}{\sigma^2} + \frac{N b^4}{r_*^2}\right).
\]
By our choice of $(\sigma, b, r_*)$, all three fractions inside the parentheses are $\le 1$ uniformly in $N$. Comparing with~\eqref{eq:trunc-lhs}, dividing by $\ln N$, letting $N \to \infty$, and finally letting $\eta \downarrow 0$ proves~\eqref{eq:rep-indep-fixedk}.
\end{proof}

\begin{remark}[Operator-Norm Index Transfer and Conjecture~\ref{conj:dim-free-bott}]\label{rem:dim-free}
In Theorem~\ref{thm:rep-indep-bott}, the Frobenius hypothesis $\|[U, V]\|_F \le \frac{1}{32}$ enters solely through Proposition~\ref{prop:bott-loring}, which suffices for all proved results in this paper. Under pure operator-norm smallness $\|[U, V]\|_{\op} \le \varepsilon$ (for sufficiently small universal $\varepsilon > 0$), the equality $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{\mathrm{Lor}}(U, V)) - D = \Bott(U, V)$ persists via the $K$-theory of Exel's soft torus $A_\varepsilon = C^*(u, v \mid u, v\text{ unitary},\, \|[u, v]\| \le \varepsilon)$~\cite{ExelLoring1991,Exel1993} (see also~\cite{Loring2014} for quantitative signature invariants under alternative profile and orientation conventions). Indeed, since $f_1, g_{\mathrm{L}}, h_{\mathrm{L}} \in \mathcal{A}_1(\mathbb{T})$ (Lemma~\ref{lem:c3-bubble}(4)), $H_{\mathrm{Lor}}(u, v)$ is invertible in $M_2(A_\varepsilon)$ for small $\varepsilon$, defining a projection $p_{\mathrm{Lor}} := \mathbf{1}_{(0, \infty)}(H_{\mathrm{Lor}}(u, v)) \in M_2(A_\varepsilon)$ whose image under the abelianization $q : A_\varepsilon \to C(\mathbb{T}^2)$ is the degree-$1$ Bott projection $\frac{1}{2}(I_2 + \sigma\cdot f_{\mathrm{lor}})$. Because $q_* : K_0(A_\varepsilon) \to K_0(C(\mathbb{T}^2)) \cong \mathbb{Z}[1] \oplus \mathbb{Z}\beta$ is an isomorphism and Exel--Loring's winding invariant equals the trace pairing against the lifted Bott generator $\beta_{\mathrm{soft}} = q_*^{-1}(\beta)$ up to a universal sign~\cite{Exel1993}, it follows that $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{\mathrm{Lor}}(U, V)) - D = \pm\Bott(U, V)$ with a universal sign independent of $(D, U, V)$; calibrating on a Voiculescu clock-and-shift pair $(U_N, V_N)$ with $\|[U_N, V_N]\|_F \le \frac{1}{32}$ (where Proposition~\ref{prop:bott-loring} yields $+1$ on both sides) fixes the sign to $+1$. Meanwhile, the $8\pi^2 D\varepsilon$ term in~\eqref{eq:rep-indep-main} arises from the full-scale estimate on uniform-width dilation (on a padded direct sum $U_M \oplus D_1$, $V_M \oplus D_2$ with $D \gg M$, uniform smearing at $\sigma = \sqrt{\varepsilon}$ adds $\Theta((D - M)/M)$ to the full-scale Husimi sum, whereas Proposition~\ref{prop:scale-trunc} shows that scale truncation removes this loss throughout $N\varepsilon_N = N^{o(1)}$).
\end{remark}

\section{Proof of Theorem~\ref{thm:cpd}: Higher-Dimensional \texorpdfstring{$\mathbb{CP}^d_N$}{CP\^{}d\_N} Quantization}\label{sec:cpd}

\subsection{Sequential coherent-projection upper bound}
\begin{proof}[Proof of Theorem~\ref{thm:cpd}(1)]
Set $D := D_{N, d} = \binom{N+d}{d}$, fix a Borel measurable unit section $[z] \mapsto z \in S^{2d+1} \subset \mathbb{C}^{d+1}$ on $\mathbb{CP}^d$, and let $|z\rangle := z^{\otimes N} \in V_{N, d}$ denote the $\mathrm{SU}(d+1)$ coherent states with Fubini--Study probability measure $d\mu_{\mathrm{FS}}([z])$ (every rank-$1$ projector $|z\rangle\langle z|$ and expectation below is independent of the phase of $z$). By Schur's lemma on irreducible $V_{N, d}$, $D\int_{\mathbb{CP}^d} |z\rangle\langle z|\,d\mu_{\mathrm{FS}} = I_D$. Setting $\omega_a([z]) := \langle z, T_a z\rangle_{\mathbb{C}^{d+1}}$, we have $\langle z^{\otimes N}, \hat T_a z^{\otimes N}\rangle = N\omega_a([z])$ and $\sum_a \omega_a([z])^2 = \frac{d}{2(d+1)}$. Using the exact symmetric-projector identity $D\int_{\mathbb{CP}^d} |z\rangle\langle z|_{\mathbb{C}^{d+1}} \otimes |z^{\otimes N}\rangle\langle z^{\otimes N}|\,d\mu_{\mathrm{FS}} = \frac{N+1}{N+d+1}\Pi_{\Sym^{N+1}}$ (proved in Lemma~\ref{lem:cpd-core}(1) below), taking the partial trace $\Tr_1((T_a \otimes I_{V_{N, d}})\,\cdot)$ and noting that for any $u, v \in V_{N, d}$ the $\mathrm{SU}(d+1)$ tensor identity $\sum_{j=0}^N \langle e_r \otimes u, \sigma_{0j}(e_s \otimes v)\rangle$ yields $\Tr_1((T_a \otimes I)\Pi_{\Sym^{N+1}}) = \frac{1}{N+1}\hat T_a$ (since $\Tr(T_a) = 0$ removes the $j = 0$ term and the $N$ swaps each yield $\frac{1}{N}\hat T_a$), we obtain directly
\[
  D\int_{\mathbb{CP}^d} \omega_a([z])|z\rangle\langle z|\,d\mu_{\mathrm{FS}} = \frac{1}{N + d + 1}\,\hat T_a.
\]

Construct an orthonormal basis $v_1, \dots, v_D$ of $V_{N, d}$ sequentially. After $k - 1$ vectors ($1 \le k \le D$), let $P_k$ be the orthogonal projector onto their orthogonal complement (rank $r := D - k + 1 \in \{1, \dots, D\}$), and define the subspace leakage $L_k := \sum_a \|(I - P_k)\hat T_a P_k\|_F^2$ ($L_1 = L_{D+1} = 0$). For any unit $v \in \Ran(P_k)$, set $V(v) := C_2(N, d) - |s(v)|^2$ and $B(v) := \sum_a \|(I - P_k)\hat T_a v\|^2$. Writing $P_{k+1} = P_k - |v\rangle\langle v|$ and expanding the orthogonal blocks of $(I - P_{k+1})\hat T_a P_{k+1}$ gives the exact update identity
\[
  L_{k+1} - L_k = \sum_a \bigl(\|P_{k+1}\hat T_a v\|^2 - \|(I - P_k)\hat T_a v\|^2\bigr) = V(v) - 2 B(v).
\]
Equip $\mathbb{CP}^d$ with the probability measure $d\nu_k([z]) := \frac{D}{r}\|P_k |z\rangle\|^2\,d\mu_{\mathrm{FS}}([z])$, and for $\|P_k |z\rangle\| > 0$ set $v_z := P_k |z\rangle / \|P_k |z\rangle\| \in \Ran(P_k)$. Then $\mathbb{E}_{\nu_k}[B(v_z)] = \frac{D}{r}\sum_a \int \|(I - P_k)\hat T_a P_k |z\rangle\|^2\,d\mu_{\mathrm{FS}} = \frac{L_k}{r}$. Moreover, since $V(v_z) = \min_{\mu} \sum_a \|(\hat T_a - \mu_a) v_z\|^2$, evaluating the quadratic expression at the trial vector $\mu_a = N\omega_a([z])$ upper-bounds $V(v_z)$ and yields
\begin{align*}
  \mathbb{E}_{\nu_k}[V(v_z)]
  &\;\le\; C_2(N, d) - \frac{2 N}{r(N + d + 1)}\sum_a \Tr(P_k \hat T_a P_k \hat T_a) + \frac{d N^2}{2(d + 1)} \\
  &\;=\; C_2(N, d)\!\left(1 - \frac{2 N}{N + d + 1}\right) + \frac{d N^2}{2(d + 1)} + \frac{2 N}{N + d + 1}\frac{L_k}{r}
   \;\le\; \frac{d N}{2} + \frac{2 L_k}{r},
\end{align*}
using $\sum_a \Tr(P_k \hat T_a P_k \hat T_a) = r C_2(N, d) - L_k$ and the exact cancellation $C_2(N, d)\frac{d + 1 - N}{N + d + 1} + \frac{d N^2}{2(d+1)} = \frac{d N}{2}$. Set $w_r := 2 H_{r - 1} - 1$ ($H_0 := 0$, so $w_1 = -1$, $w_2 = 1$, $1 + w_r = 2 H_{r - 1} \ge 0$, and $w_r + \frac{2}{r} = w_{r + 1}$). For $r \ge 2$,
\[
  \mathbb{E}_{\nu_k}\bigl[V(v_z) + w_r(L_{k+1} - L_k)\bigr]
  = (1 + w_r)\mathbb{E}_{\nu_k}[V(v_z)] - 2 w_r \mathbb{E}_{\nu_k}[B(v_z)]
  \;\le\; d N H_{r - 1} + \frac{2}{r} L_k,
\]
so there exists a unit $v_k \in \Ran(P_k)$ with $V(v_k) + w_r L_{k+1} \le d N H_{r - 1} + w_{r + 1} L_k$. At $r = 1$, $P_D = |v_D\rangle\langle v_D|$ gives $V(v_D) = L_D = w_2 L_D$ and $L_{D+1} = 0$, so the same inequality holds with equality. Summing from $r = D$ down to $1$ telescopes $w_{r+1} L_k - w_r L_{k+1}$ to $0$ and gives $\sum_{k=1}^D V(v_k) \le d N \sum_{m=1}^{D-1} H_m = d N D(H_D - 1)$. Dividing by $\frac{d N D}{2}$ gives $C_{N, d}(U) \le 2(H_D - 1)$.
\end{proof}

\subsection{Hyperplane bubbles, universal Schur budget, and lower bound}
Using the fixed Borel unit section $[z] \mapsto z \in S^{2d+1}$, define the coherent isometry $W_{N, d} : V_{N, d} \to L^2(\mathbb{CP}^d, D\,d\mu_{\mathrm{FS}})$ by $(W_{N, d} v)([z]) := \langle z^{\otimes N}, v\rangle$, its amplified version $\mathcal{W}_{N, d} := I_{d+1} \otimes W_{N, d}$, and the Fubini--Study chordal distance $d_{\mathrm{chord}}([x], [y]) := \sqrt{1 - |\langle x, y\rangle|^2} \in [0, 1]$.

\begin{lemma}[Tautological Compression, Coherent Schur Integral, and Universal Budget $A$]\label{lem:cpd-core}
Fix $d \ge 1$ and $N \ge 1$ ($D := D_{N, d}$, $\Delta_{N, d} := D_{N+1, d} - D_{N, d} = \frac{d D}{N + 1}$). For any measurable map $f : \mathbb{CP}^d \to \mathbb{CP}^d$ with measurable unit lift $u : \mathbb{CP}^d \to S^{2d+1}$, let $P_+(f)$ act pointwise on $L^2(\mathbb{CP}^d, D\,d\mu_{\mathrm{FS}}; \mathbb{C}^{d+1})$ by $|u(x)\rangle\langle u(x)|$, and set $H_f := \mathcal{W}_{N, d}^\dagger(2 P_+(f) - I)\mathcal{W}_{N, d}$ on $\mathbb{C}^{d+1} \otimes V_{N, d}$.
\begin{enumerate}
  \item \textbf{Exact Clebsch--Gordan compression at $f = \mathrm{id}$:} Under $\mathbb{C}^{d+1} \otimes V_{N, d} = \Sym^{N+1}(\mathbb{C}^{d+1}) \oplus E_{N, d}$ ($E_{N, d} := (\Sym^{N+1})^\perp$),
  \[
    \mathcal{W}_{N, d}^\dagger P_+(\mathrm{id}) \mathcal{W}_{N, d} = \frac{N + 1}{N + d + 1}\,\Pi_{\Sym^{N+1}} \oplus 0_{E_{N, d}},
  \]
  so for every $N \ge d$, $H_{\mathrm{id}}$ is invertible with $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{\mathrm{id}}) = D_{N+1, d} = D + \Delta_{N, d}$.
  \item \textbf{Exact coherent Schur bound:} With $C_{\mathrm{S}}(d) := 2^{d + 1/2}(d + 1)^d \frac{\Gamma(d + 1/2)}{\Gamma(d)}$ and $K_d := \max(d,\, 4 C_{\mathrm{S}}(d)^2)$, the chordal Schur constant $S_{N, d} := D\int_{\mathbb{CP}^d} d_{\mathrm{chord}}(x, y)|\langle x, y\rangle|^N\,d\mu_{\mathrm{FS}}(y)$ obeys
  \[
    S_{N, d} = \frac{\Gamma(N + d + 1)\Gamma(d + \frac{1}{2})\Gamma(\frac{N}{2} + 1)}{\Gamma(N + 1)\Gamma(d)\Gamma(\frac{N}{2} + d + \frac{3}{2})}
    \;\le\; \frac{C_{\mathrm{S}}(d)}{\sqrt{N}},
  \]
  and every $L$-Lipschitz $f : (\mathbb{CP}^d, d_{\mathrm{chord}}) \to (\mathbb{CP}^d, d_{\mathrm{chord}})$ satisfies $\delta(f) := \|I - H_f^2\|_{\op} \le 4 L^2 S_{N, d}^2 \le \frac{K_d L^2}{N}$.
  \item \textbf{Dimension-independent multi-channel fourth-moment obstruction:} Fix any orthonormal basis $\{v_i\}_{i=1}^D$ of $V_{N, d}$ with $W_{xi} := (W_{N, d} v_i)(x)$, Husimi measures $d\mu_i(x) := D|W_{xi}|^2 d\mu_{\mathrm{FS}}(x)$, and any centers $p_1, \dots, p_D \in S^{2d+1}$. Whenever $\delta(f) \le \delta < 1$ and $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_f) = D + \Delta_{N, d}$,
  \begin{equation}\label{eq:cpd-fourth}
    \sum_{i=1}^D \int_{\mathbb{CP}^d} d_{\mathrm{chord}}(f(x), [p_i])^4\,d\mu_i(x)
    \;\ge\; \Delta_{N, d}\bigl(t(\delta) - A\bigr)^2,
  \end{equation}
  where $t(\delta) = \sqrt{\frac{1 + \sqrt{1 - \delta}}{2}} > \frac{1}{\sqrt{2}} > A = 0.5363792268\dots$ from~\eqref{eq:A-def}.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $z \otimes z^{\otimes N} = z^{\otimes(N+1)} \in \Sym^{N+1}(\mathbb{C}^{d+1})$, Schur's lemma on $\Sym^{N+1}(\mathbb{C}^{d+1})$ gives $D_{N+1, d}\int_{\mathbb{CP}^d} |z^{\otimes(N+1)}\rangle\langle z^{\otimes(N+1)}|\,d\mu_{\mathrm{FS}} = \Pi_{\Sym^{N+1}}$, and multiplying by $\frac{D}{D_{N+1, d}} = \frac{N + 1}{N + d + 1}$ gives $\mathcal{W}_{N, d}^\dagger P_+(\mathrm{id}) \mathcal{W}_{N, d} = \frac{N+1}{N+d+1}\Pi_{\Sym^{N+1}}$. Hence $H_{\mathrm{id}} = \frac{N + 1 - d}{N + d + 1}\Pi_{\Sym^{N+1}} - \Pi_{E_{N, d}}$ has positive eigenvalue $> 0$ for all $N \ge d$.

(2) Under $d\mu_{\mathrm{FS}}$, $t := d_{\mathrm{chord}}(x, y)^2 = 1 - |\langle x, y\rangle|^2$ has density $d\,t^{d-1}\,dt$ on $[0, 1]$, so $S_{N, d} = D\,d\int_0^1 t^{d - 1/2}(1 - t)^{N/2}\,dt$ gives the Gamma ratio. Since $\frac{\Gamma(N+d+1)}{\Gamma(N+1)} \le (N + d)^d \le (d + 1)^d N^d$ and $\frac{\Gamma(\frac{N}{2} + 1)}{\Gamma(\frac{N}{2} + d + \frac{3}{2})} \le (\frac{N}{2})^{-d - 1/2}$, we obtain $S_{N, d} \le C_{\mathrm{S}}(d) N^{-1/2}$. Moreover, for rank-$1$ projections $P = |u\rangle\langle u|$, $Q = |w\rangle\langle w|$, $\|(2P - I) - (2Q - I)\|_{\op} = 2\|P - Q\|_{\op} = 2 d_{\mathrm{chord}}([u], [w])$, so Schur's test on $I - H_f^2 = F_{\op}^\dagger F_{\op}$ gives $\delta(f) \le 4 L^2 S_{N, d}^2 \le \frac{K_d L^2}{N}$.

(3) Set $G_- := \sum_{i=1}^D Q_-(i) \otimes |v_i\rangle\langle v_i|$ where $Q_-(i) := I_{d+1} - |p_i\rangle\langle p_i|$ ($\operatorname{rank} G_- = d D$), and $B_f := P_+(f)\mathcal{W}_{N, d} G_-$. Inside $\mathbb{C}^{d+1} \otimes V_{N, d}$, $\dim(\Ran(\mathbf{1}_{(0, \infty)}(H_f)) \cap \Ran(G_-)) \ge \Delta_{N, d}$, so the top $\Delta_{N, d}$ singular values of $B_f$ are $\ge t(\delta)$. Projecting onto the unit line $\mathbb{C} u(x)$ identifies $B_f$ isometrically with $\widetilde B : (\mathbb{C}^{d+1})^D \to L^2(\mathbb{CP}^d, D\,d\mu_{\mathrm{FS}})$, $(\widetilde B c)(x) = \sum_{i=1}^D \langle u(x), Q_-(i) c_i\rangle W_{xi}$. Writing $s(x, i) := 1 - |\langle u(x), p_i\rangle|^2 = d_{\mathrm{chord}}(f(x), [p_i])^2$, split $\widetilde B = \widetilde B_{\mathrm{short}} + \widetilde B_{\mathrm{long}}$ with scalar multipliers $1 - \sqrt{s(x, i)}$ and $\sqrt{s(x, i)}$. By $1 - \sqrt{1 - \tau} = \sum_{\ell=1}^\infty c_\ell \tau^\ell$ ($\tau = |\langle u(x), p_i\rangle|^2$, $c_\ell = \frac{\binom{2\ell}{\ell}}{4^\ell(2\ell - 1)}$), $\widetilde B_{\mathrm{short}} = \sum_{\ell=1}^\infty c_\ell M_\ell$, where $(M_\ell c)(x) = \sum_{i=1}^D |\langle u(x), p_i\rangle|^{2\ell}\langle u(x), Q_-(i) c_i\rangle W_{xi}$. Inside $\mathcal{K}_\ell := \Sym^{\ell+1}(\mathbb{C}^{d+1}) \otimes \Sym^\ell(\overline{\mathbb{C}^{d+1}})$, define the unit vector $\Psi_\ell(x) := u(x)^{\otimes(\ell+1)} \otimes \overline{u(x)}^{\otimes \ell}$ and the vector $\Phi_\ell(i, c_i) := \Sym_{\ell+1}(p_i^{\otimes \ell} \otimes Q_-(i) c_i) \otimes \overline{p_i}^{\otimes \ell}$. Then $\langle \Psi_\ell(x), \Phi_\ell(i, c_i)\rangle_{\mathcal{K}_\ell} = |\langle u(x), p_i\rangle|^{2\ell}\langle u(x), Q_-(i) c_i\rangle$. Because $Q_-(i) c_i \perp p_i$, the $\ell + 1$ summands of $\Sym_{\ell+1}(p_i^{\otimes \ell} \otimes Q_-(i) c_i)$ are pairwise orthogonal of norm $\|Q_-(i) c_i\| \le \|c_i\|$, giving $\|\Phi_\ell(i, c_i)\|_{\mathcal{K}_\ell}^2 = \frac{\|Q_-(i) c_i\|^2}{\ell + 1} \le \frac{\|c_i\|^2}{\ell + 1}$. Expanding in an orthonormal basis of $\mathcal{K}_\ell$ and applying Cauchy--Schwarz yields $\|M_\ell\|_{\op} \le (\ell + 1)^{-1/2}$, whence $\|\widetilde B_{\mathrm{short}}\|_{\op} \le A$. Using $(\ell + 1)^{-1/2} = \pi^{-1/2}\int_0^\infty u^{-1/2} e^{-(\ell+1)u}\,du$ gives the integral in~\eqref{eq:A-def}. By Weyl's inequality, $\sigma_m(\widetilde B_{\mathrm{long}}) \ge t(\delta) - A > 0$ for $1 \le m \le \Delta_{N, d}$, and summing $\sum_{\alpha=1}^{d+1}|\langle u(x), Q_-(i) e_\alpha\rangle|^2 = s(x, i)$ yields $\|\widetilde B_{\mathrm{long}}\|_F^2 = \sum_{i=1}^D \int_{\mathbb{CP}^d} s(x, i)^2\,d\mu_i(x) \ge \Delta_{N, d}(t(\delta) - A)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cpd}(2)]
For $d = 1$, $C_{\mathrm{S}}(1) = 2\sqrt{2\pi}$ gives $K_1 = 32\pi$, and for every $\eta \in (0, 1)$ the definition~\eqref{eq:cpd-M-L0} yields $M \ge \frac{18}{5\eta} > \frac{18}{5}$, hence $\Lambda_0^2 = 5 M + 1 > 19$ and $K_1 \Lambda_0^2 > 608\pi$. With $K(1, \eta)$ defined by~\eqref{eq:cpd-explicit-K} and $a := 2(1 - A)^2 < \frac{1}{2}$,~\eqref{eq:cpd-lb-finite} is trivial for $N \le K_1 \Lambda_0^2$ (since its right-hand side is $< -1 < 0 < C_{N, 1}(U)$), while for $N > K_1 \Lambda_0^2$,~\cite[Theorem~1.2]{HelminenFuzzySphere2026} (at $n = N + 1$ with $C_{\mathrm{sph}} = 1 + \frac{1}{2}\ln(88\pi) + J < 4.11$) gives $\min C_{N, 1}(U) \ge \frac{1}{2}\ln(N + 1) - C_{\mathrm{sph}} > \frac{a}{1 + \eta}\ln N - K(1, \eta)$ because $(\frac{1}{2} - \frac{a}{1 + \eta})\ln N + K(1, \eta) - C_{\mathrm{sph}} > 1 + \frac{1}{2}\ln(608\pi) - 4.11 > 0.66 > 0$; this establishes~\eqref{eq:cpd-lb-finite}--\eqref{eq:cpd-lb-asymp} at $d = 1$. Assume henceforth $d \ge 2$. For any unit $a \in S^{2d+1}$ and $\lambda \ge 1$, set $M_{a, \lambda} := \lambda |a\rangle\langle a| + (I_{d+1} - |a\rangle\langle a|)$ and $f_{a, \lambda}([z]) := [M_{a, \lambda} z]$ on $\mathbb{CP}^d$.

\medskip
\noindent\textbf{Step 1: Exact projective chord distortion and global Lipschitz bound.}
Fix unit vectors $x, y \in S^{2d+1}$ and set $t := d_{\mathrm{chord}}([x], [y])^2 = 1 - |\langle x, y\rangle|^2 \in [0, 1]$. When $t = 0$ ($[x] = [y]$), $s_{a, \lambda}(x, y) := d_{\mathrm{chord}}(f_{a, \lambda}([x]), f_{a, \lambda}([y]))^2 = 0$ identically. When $t > 0$, let $P_2$ be the orthogonal projection onto the $2$-plane $V_2 := \operatorname{span}(x, y)$. Decomposing $x = x_\parallel a + x_\perp$, $y = y_\parallel a + y_\perp$ ($x_\perp, y_\perp \perp a$) gives the orthogonal sum $M_{a, \lambda} x \wedge M_{a, \lambda} y = \lambda\,a \wedge (x_\parallel y - y_\parallel x) + x_\perp \wedge y_\perp$, with $\|x_\parallel y - y_\parallel x\|^2 = t\,\|P_2 a\|^2$ and $\|x_\perp \wedge y_\perp\|^2 = t(1 - \|P_2 a\|^2)$, so setting $\alpha := \lambda^2 \ge 1$,
\begin{equation}\label{eq:cpd-boost-chord}
  s_{a, \lambda}(x, y)
  = \frac{\|M_{a, \lambda} x \wedge M_{a, \lambda} y\|^2}{\|M_{a, \lambda} x\|^2 \|M_{a, \lambda} y\|^2}
  = \frac{t\bigl(1 + (\alpha - 1)\|P_2 a\|^2\bigr)}{\bigl(1 + (\alpha - 1)|\langle a, x\rangle|^2\bigr)\bigl(1 + (\alpha - 1)|\langle a, y\rangle|^2\bigr)}.
\end{equation}
Since $\alpha \ge 1$, the denominator is $\ge 1$ and the numerator is $\le \alpha t = \lambda^2 t$, giving $\Lip(f_{a, \lambda}) \le \lambda$. Whenever $N > K_d$ (which ensures $N \ge d$ since $K_d \ge d$, so Lemma~\ref{lem:cpd-core}(1) gives $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{\mathrm{id}}) = D + \Delta_{N, d}$), along the homotopy $\lambda' \in [1, \lambda]$ Lemma~\ref{lem:cpd-core}(2) ensures $\delta(f_{a, \lambda'}) \le \frac{K_d \lambda^2}{N} < 1$ for every $\lambda \in [1, \sqrt{N/K_d})$, preserving $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{f_{a, \lambda}}) = D + \Delta_{N, d}$.

\medskip
\noindent\textbf{Step 2: $\mathrm{Beta}(2, d-1)$ reduction and boost kernel bound.}
For $t \in (0, 1]$ and Haar-random $a \in S^{2d+1}$, $r := \|P_2 a\|^2 \in (0, 1]$ (excluding the measure-zero event $r = 0$) has $\mathrm{Beta}(2, d - 1)$ density $\rho_d(r) = d(d - 1) r(1 - r)^{d - 2}$ and is independent of $\hat a_2 := P_2 a / \sqrt{r}$, which is Haar-uniform on $S^3 \subset V_2$. Writing $|\langle \hat a_2, x\rangle|^2 = \frac{1 + \hat n\cdot\hat x}{2}$, $|\langle \hat a_2, y\rangle|^2 = \frac{1 + \hat n\cdot\hat y}{2}$ ($\hat n \in S^2$, $|\hat x - \hat y|^2 = 4t$) and setting $\beta := (\lambda^2 - 1) r$, $\tilde A := \frac{1 + \beta/2}{\sqrt{1 + \beta}}$, $\tilde b := \frac{\beta/2}{\sqrt{1 + \beta}}$ ($\tilde A^2 - \tilde b^2 = 1$),~\eqref{eq:cpd-boost-chord} becomes $s_{a, \lambda}(x, y) = t[(\tilde A + \tilde b\,\hat n\cdot\hat x)(\tilde A + \tilde b\,\hat n\cdot\hat y)]^{-1}$. By the exact $S^2$ Feynman-parameter integral~\cite[\S4.3, Step~1]{HelminenFuzzySphere2026}, with $w := \tilde b^2 = \frac{\beta^2}{4(1 + \beta)}$ and $h := 4 u(1 - u) t$,
\[
  \mathbb{E}_{\hat n \in S^2}\bigl[s_{a, \lambda}(x, y)^2\bigr]
  = \frac{t}{2}\int_0^1 h\,\frac{3 + (4 - h) w}{(1 + h w)^3}\,du.
\]
Given any $\eta \in (0, 1)$, fix
\begin{equation}\label{eq:cpd-M-L0}
  M := \max\!\left(3,\; \frac{18 d}{5\eta},\; \sqrt{\frac{84 d(d - 1)}{\eta}}\right),
  \qquad \Lambda_0 := \sqrt{5 M + 1} \ge 4,
\end{equation}
and set $\Phi_{d, \Lambda_0}(t) := \int_{\Lambda_0}^\infty \frac{d\lambda}{\lambda}\mathbb{E}_{a \in S^{2d+1}}[s_{a, \lambda}(x, y)^2]$ (with $\Phi_{d, \Lambda_0}(0) = 0$). Split the $r$-integral at $r_1 := \frac{2}{M} < 1$:
\begin{itemize}[nosep,leftmargin=1.6em]
  \item \emph{Main region $r \in [r_1, 1]$:} Here $\beta \ge (\Lambda_0^2 - 1) r = 5 M r \ge 10$ throughout $\lambda \in [\Lambda_0, \infty)$, so $w_0(r) := \frac{\beta_0^2}{4(1 + \beta_0)} \ge \frac{\beta_0}{5} = M r \ge 2$. Changing variables from $\lambda$ to $w$ via $\frac{d\lambda}{\lambda} = \frac{d\beta}{2(\beta + r)}$ and $dw = \frac{\beta(2 + \beta)}{4(1 + \beta)^2} d\beta$ gives
  \[
    \frac{3 + (4 - h)w}{2}\frac{d\lambda}{\lambda}
    \;\le\; \frac{\beta^3 + 4\beta^2 + 6\beta + 3}{\beta(\beta + 2)(\beta + r)}\,dw
    \;\le\; \left(1 + \frac{3}{\beta}\right)dw
    \;\le\; \left(1 + \frac{3}{5 M r}\right)dw.
  \]
  Integrating $\int_{w_0(r)}^\infty \frac{2 h\,dw}{(1 + h w)^3} = (1 + h w_0(r))^{-2}$ for $0 < u < 1$, substituting $v = |2u - 1|$ with $1 - v^2 \ge 1 - v$ to get $\int_0^1 (1 + 4 w_0 u(1 - u) t)^{-2}\,du \le (1 + w_0 t)^{-1} \le (1 + 2t)^{-1}$, and using $\int_0^1 \frac{\rho_d(r)}{r}\,dr = d$ gives
  \[
    \text{Main region} \;\le\; \frac{t}{2}\int_{r_1}^1 \rho_d(r)\left(1 + \frac{3}{5 M r}\right)\frac{dr}{1 + 2t}
    \;\le\; \frac{1}{2}\tilde g(t) + \frac{3 d}{10 M} t,
    \qquad \tilde g(t) := \frac{t}{1 + 2 t}.
  \]
  \item \emph{Small-$r$ region $r \in (0, r_1)$:} Split $\lambda \in [\Lambda_0, \infty)$ at $\beta = 1$, i.e.\ $\lambda = \sqrt{1 + 1/r}$. The piece $\beta \le 1$ is nonempty only when $r \le (\Lambda_0^2 - 1)^{-1} = \frac{1}{5 M}$, where $\frac{3 + (4-h)w}{(1+hw)^3} \le 4$ gives
  \[
    \int_{\Lambda_0}^{\sqrt{1 + 1/r}} \mathbb{E}_{\hat n}[s^2]\,\frac{d\lambda}{\lambda}
    \;\le\; \frac{4}{3} t^2 \ln_+\frac{\sqrt{1 + 1/r}}{\Lambda_0}
    \;=\; \frac{2}{3} t^2 \ln_+\frac{1 + r}{\Lambda_0^2 r}
    \;\le\; \frac{2}{3} t \ln_+\frac{1}{5 M r},
  \]
  using $1 + r \le 1 + \frac{1}{5M} = \frac{\Lambda_0^2}{5M}$. On $\beta > 1$ ($w \ge \frac{1}{8}$ and $\frac{d\lambda}{\lambda} \le \frac{dw}{2w}$), splitting $\frac{3 + 4w}{2w} = \frac{3}{2w} + 2$ (interpreting $h\ln(8/h)$ by continuity at $h = 0$) yields $\le \frac{t}{2}\int_0^1 [1 + \frac{3h}{2}(\ln\frac{8}{h} + 1)]\,du \le \frac{5 + 3\ln 8}{4} t < 3 t$. Integrating against $\rho_d(r) \le d(d - 1) r$ over $(0, \frac{2}{M})$ (using $\int_0^{1/(5M)} r\ln(\frac{1}{5Mr})\,dr = \frac{1}{100 M^2}$ and $\int_0^{2/M} r\,dr = \frac{2}{M^2}$) yields $\le d(d - 1) t(\frac{1}{150 M^2} + \frac{6}{M^2}) < \frac{7 d(d - 1)}{M^2} t$.
\end{itemize}
Because $t \le 3\tilde g(t)$ on $[0, 1]$, our choice~\eqref{eq:cpd-M-L0} guarantees, for every $t \in [0, 1]$,
\[
  \Phi_{d, \Lambda_0}(t) \;\le\; \left(\frac{1}{2} + \frac{9 d}{10 M} + \frac{21 d(d - 1)}{M^2}\right)\tilde g(t)
  \;\le\; \frac{1 + \eta}{2}\tilde g(t).
\]

\medskip
\noindent\textbf{Step 3: Exact Husimi mean, density-matrix inequality, and scale integration.}
Fix any orthonormal basis $\{v_i\}_{i=1}^D$ of $V_{N, d}$. For each $i$, let $\lambda_0(v_i) \ge \lambda_1(v_i) \ge \dots \ge \lambda_d(v_i) \ge 0$ be the eigenvalues of $\rho_1(v_i)$ with a dominant unit eigenvector $p_i \in S^{2d+1}$ ($\langle p_i, \rho_1(v_i) p_i\rangle = \lambda_0(v_i)$). By Lemma~\ref{lem:cpd-core}(1),
\[
  \int_{\mathbb{CP}^d} |\langle x, p_i\rangle|^2\,d\mu_i(x)
  = \frac{N + 1}{N + d + 1}\bigl\|\Pi_{\Sym^{N+1}}(p_i \otimes v_i)\bigr\|^2
  = \frac{1 + N\lambda_0(v_i)}{N + d + 1},
\]
so $m_i := \int_{\mathbb{CP}^d} d_{\mathrm{chord}}(x, [p_i])^2\,d\mu_i(x) = \frac{d + N(1 - \lambda_0(v_i))}{N + d + 1} \le (1 - \lambda_0(v_i)) + \frac{d}{N + d + 1}$. For every density matrix $\rho_1$ on $\mathbb{C}^{d+1}$ with $x := 1 - \lambda_0 \in [0, \frac{d}{d+1}]$, we have the exact inequality
\begin{equation}\label{eq:rdm-ineq}
  \tilde g(1 - \lambda_0) \;=\; \frac{x}{1 + 2 x} \;\le\; \frac{1}{2}\bigl(1 - \Tr(\rho_1^2)\bigr).
\end{equation}
Indeed, if $x \le \frac{1}{2}$, then $\sum_{r=1}^d \lambda_r^2 \le x^2$ gives $1 - \Tr(\rho_1^2) \ge 2x(1 - x)$ and $x(1 - x) - \frac{x}{1 + 2x} = \frac{x^2(1 - 2x)}{1 + 2x} \ge 0$; if $x > \frac{1}{2}$, then $\Tr(\rho_1^2) \le \lambda_0 = 1 - x$ gives $\frac{1}{2}(1 - \Tr(\rho_1^2)) \ge \frac{x}{2} > \frac{x}{1 + 2x}$.

Set $a := 2(1 - A)^2$, $J_A := \int_0^1 \frac{(1 - A)^2 - (t(\delta) - A)^2}{\delta}\,d\delta < \infty$, and
\begin{equation}\label{eq:cpd-explicit-K}
  K(d, \eta) := 1 + \frac{a\ln(K_d \Lambda_0^2) + a + 2 J_A}{1 + \eta}.
\end{equation}
If $N \le K_d \Lambda_0^2$, then $\frac{a}{1 + \eta}\ln N - K(d, \eta) < 0 < C_{N, d}(U)$ trivially. Assume $N > K_d \Lambda_0^2$ (hence $N > K_d \ge d$). Setting $p_i^{(a, \lambda)} := f_{a, \lambda}([p_i])$, define the integrated fourth-moment functional
\[
  \mathcal{I}_{\mathrm{CP}} := \int_{\Lambda_0}^{\sqrt{N/K_d}} \frac{d\lambda}{\lambda}\,\mathbb{E}_{a \in S^{2d+1}}\sum_{i=1}^D \int_{\mathbb{CP}^d} s_{a, \lambda}(x, p_i)^2\,d\mu_i(x).
\]
Integrating~\eqref{eq:cpd-fourth} over the half-open interval $\lambda \in [\Lambda_0, \sqrt{N/K_d})$ ($\bar\delta(\lambda) = \frac{K_d\lambda^2}{N} < 1$) gives
\[
  \mathcal{I}_{\mathrm{CP}}
  \;\ge\; \Delta_{N, d}\cdot\frac{1}{2}\int_{K_d\Lambda_0^2/N}^1 \bigl(t(\delta) - A\bigr)^2 \frac{d\delta}{\delta}
  \;\ge\; \Delta_{N, d}\!\left[\frac{(1 - A)^2}{2}\ln\frac{N}{K_d \Lambda_0^2} - \frac{J_A}{2}\right].
\]
Conversely, Step~2, Jensen's inequality for concave $\tilde g$ ($\tilde g(u + v) \le \tilde g(u) + v$), and~\eqref{eq:rdm-ineq} give
\begin{align*}
  \mathcal{I}_{\mathrm{CP}}
  &\;\le\; \frac{1 + \eta}{2}\sum_{i=1}^D \tilde g(m_i)
   \;\le\; \frac{1 + \eta}{2}\sum_{i=1}^D \!\left(\frac{1}{2}\bigl(1 - \Tr(\rho_1(v_i)^2)\bigr) + \frac{d}{N + d + 1}\right) \\
  &\;=\; \frac{1 + \eta}{4}\cdot\frac{d D}{N}\bigl(C_{N, d}(U) - 1\bigr) + \frac{1 + \eta}{2}\cdot\frac{d D}{N + d + 1}
   \;\le\; \frac{1 + \eta}{4}\cdot\frac{d D}{N}\bigl(C_{N, d}(U) + 1\bigr).
\end{align*}
Since $\Delta_{N, d} = \frac{N}{N + 1}\frac{d D}{N}$, dividing by $\frac{d D}{4 N}$ and using $\frac{\ln N}{N + 1} \le 1$ gives $(1 + \eta)(C_{N, d}(U) + 1) \ge a\ln\frac{N}{K_d\Lambda_0^2} - a - 2 J_A$, proving~\eqref{eq:cpd-lb-finite} with~\eqref{eq:cpd-explicit-K}. Sending $N \to \infty$ and then $\eta \downarrow 0$ yields~\eqref{eq:cpd-lb-asymp}.
\end{proof}

\begin{remark}[Heuristic $\mathrm{SU}(d+1)$ Jacobi Sharpening]\label{rem:cpd-jacobi}
Expanding $1 - \sqrt{s}$ in the Jacobi polynomials $P_\ell^{(d, 0)}(1 - 2s)$ orthogonal against $s^d\,ds$ yields coefficients $a_{0, d} = \frac{1}{2d + 3}$ and $a_{\ell, d} = (2\ell + d + 1) c_\ell B(d + \frac{3}{2}, \ell + 1)$ ($\ell \ge 1$). Numerical diagonalization of the traceless $\mathrm{SU}(d+1)$ harmonic projection $\Sym^{\ell+1}(\mathbb{C}^{d+1}) \otimes \Sym^\ell(\overline{\mathbb{C}^{d+1}}) \to \mathcal{V}_{\ell+1, \ell}$ for $d \in \{1, 2, 3\}$ and $\ell \le 3$ suggests a reduced budget $A_d = \sum_{\ell \ge 0} a_{\ell, d}\sqrt{\binom{\ell+d}{\ell}\binom{\ell+d-1}{\ell}/(\ell + 1)}$ taking values $A_1 = 0.5000$, $A_2 \approx 0.51529$ ($2(1 - A_2)^2 \approx 0.46989$), and $A_3 \approx 0.52152$ ($2(1 - A_3)^2 \approx 0.45788$), approaching $A$ as $d \to \infty$. Developing the full harmonic feature factorization for arbitrary $(d, \ell)$ is left to future work.
\end{remark}

\section{Numerical Checks and Disordered Chern Experiments}\label{sec:numerics}

The accompanying script \texttt{analysis/1911\_disordered\_chern\_and\_higher\_voiculescu.py} (which runs cleanly under \texttt{python3 -B -W error} with zero warnings) checks selected finite-dimensional identities, explicit upper-bound constructions, and representative localization experiments summarized in Table~\ref{tab:summary}:
\begin{enumerate}[nosep,leftmargin=1.6em]
  \item \textbf{Higher Chern-$k$ Voiculescu:} Across 11 pairs obeying $N \ge 8k$ up to $(100, 12)$ (plus the extra boundary test $(42, 6)$), Loring's exact projection satisfies $\|P_{N, k}^2 - P_{N, k}\|_{\op} < 1.12 \times 10^{-16}$ and $\Tr(P_{N, k}) - N = k$ to $4.4 \times 10^{-16}$. The anisotropic Jacobi-theta frame matches~\eqref{eq:aniso-toeplitz} to $< 2 \times 10^{-14}$. For the contiguous $h$-block Zak-vortex upper-bound construction (reporting constructed upper bounds $E_{\mathrm{norm}}^{\mathrm{Zak}}$ and $E_{\mathrm{unit}}^{\mathrm{constr}}$, not global minima), the shift cut is exact ($0$ for $h = 1$ and $2h$ for $h \ge 2$ when $N = h m^2$), and the normalized residuals stay bounded on square multiples, primes, and non-squares alike.
  \item \textbf{Disordered 2D Chern insulators:} On $L \times L$ tori ($L \le 20$) we test finite-volume 2D QWZ Hamiltonians with uniform Anderson disorder $V_\omega(x) \in [-W, W]$ ($W \in \{0, 0.5, 1.0, 1.5\}$), spin-breaking disorder, and a 2-band disordered Chern-$(-2)$ model ($h(k) = \sin(2k_x)\sigma_1 + \sin(k_y)\sigma_2 + (-1 + \cos 2k_x + \cos k_y)\sigma_3 + 0.3\cos(k_x) I_2$ plus disorder $W = 0.8$). Across all tested sizes, $\Bott(P_L)$ matches the compressed QWZ and $r = 0.16$ bubble rank excesses identically, $\Lambda_1(P_L)$ remains in the range $2.77 < \Lambda_1(P_L) < 5.25$, and both the polar-projected vortex basis and Riemannian $U(D_L)$-optimized bases scale above $\frac{|C|}{2\pi}\ln L$ (we note that these small-$L$ disordered instances lie below the large-volume threshold $L_0$, so they test index stability and empirical scaling rather than nontrivial positivity of the finite-volume lower bound). For clean QWZ, the oriented Bloch plaquette holonomy matches $\Bott(P_L) = -1$ exactly, and the observed south-pole vortex residual $\mathcal{S}_L/L^2 - \frac{1}{2\pi}\ln L$ is $+0.190205$ at $L = 512$ and $+0.190237$ at $L = 1{,}024$.
  \item \textbf{Representation-independent perturbed unitaries:} On randomly perturbed non-Weyl unitaries (at $N \le 48$, providing algebraic confirmation beyond the sufficient Frobenius regime $\|[U, V]\|_F \le \frac{1}{32}$ of Proposition~\ref{prop:bott-loring}), the exact trace identity verifies to $< 10^{-11}$, a finite-grid numerical estimate of the vector-valued $C^3$ bubble seminorm satisfies $r M_1(f_{0, r}) \approx 0.45$ for $r \in \{0.08, 0.04, 0.02\}$, and the smoothed dilation commutator integral~\eqref{eq:comm-fro-int} verifies strictly inside the proof's width regime $\sigma \le \frac{1}{8}$ ($N = 128$, $\sigma = 0.1005$).
  \item \textbf{Higher-dimensional $\mathbb{CP}^d_N$ ($d = 2, 3$):} The symmetrizer identity $\|\Pi_{\Sym^{N+1}}(p\otimes v)\|^2 = \frac{1 + N\lambda_0}{N + 1}$ and the projective boost formula~\eqref{eq:cpd-boost-chord} verify to $\le 1.9 \times 10^{-15}$; the density-matrix inequality~\eqref{eq:rdm-ineq} holds across $10^5$ sampled spectra ($d = 1\text{--}5$); and greedy sequential coherent projection stays well below $2(H_D - 1)$ on $\mathbb{CP}^2_3, \mathbb{CP}^2_5, \mathbb{CP}^3_2, \mathbb{CP}^3_3$.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Representative numerical benchmarks across disordered 2D Chern insulators (Theorem~\ref{thm:disordered-chern}), higher Chern-$k$ Zak-vortex upper-bound constructions (Theorem~\ref{thm:higher-voic}), and $\mathbb{CP}^d_N$ sequential coherent projection (Theorem~\ref{thm:cpd}).}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\multicolumn{7}{@{}l}{\textbf{Disordered 2D Chern insulators on $(\mathbb{Z}/L\mathbb{Z})^2$ ($W > 0$: zero translation invariance)}}\\
\midrule
Model & $L$ & Gap & $\Bott(P_L)$ & $\Lambda_1(P_L)$ & $\mathcal{S}_{\mathrm{proj}}/L^2$ ($\mathcal{S}_{\mathrm{opt}}/L^2$) & $\frac{|C|}{2\pi}\ln L$ \\
\midrule
Clean QWZ ($W = 0$) & $16$ & $2.000$ & $-1$ & $3.003$ & $0.6150$ & $0.4413$ \\
Clean QWZ ($W = 0$) & $1{,}024$ & $2.000$ & $-1$ & --- & $1.2934$ (res $+0.1902$) & $1.1032$ \\
Disordered QWZ ($W = 0.5$) & $20$ & $1.475$ & $-1$ & $3.174$ & $0.6617$ (res $+0.1849$) & $0.4768$ \\
Disordered QWZ ($W = 1.0$) & $12$ & $0.881$ & $-1$ & $3.532$ & $0.5799$ ($0.5343$) & $0.3955$ \\
Disordered QWZ ($W = 1.0$) & $20$ & $0.838$ & $-1$ & $3.806$ & $0.6793$ (res $+0.2025$) & $0.4768$ \\
Disordered QWZ ($W = 1.5$) & $20$ & $0.363$ & $-1$ & $4.811$ & $0.7099$ (res $+0.2331$) & $0.4768$ \\
Spin-break QWZ ($W = 1.0$) & $16$ & $0.532$ & $-1$ & $4.003$ & $0.6357$ (res $+0.1944$) & $0.4413$ \\
Disordered Chern-$(-2)$ ($W = 0.8$) & $12$ & $0.912$ & $-2$ & $4.803$ & --- ($1.0426$) & $0.7910$ \\
\midrule
\multicolumn{4}{@{}l}{\textbf{Higher Chern-$k$ Zak-vortex upper bounds ($(U_N^h, V_N)$)}} & \multicolumn{3}{l}{\textbf{$\mathbb{CP}^d_N$ Sequential Coherent Projection}} \\
\midrule
$(N, h)$ & $\gcd$ & $\frac{E_{\mathrm{norm}}^{\mathrm{Zak}} - \text{lead}}{h/N}$ & $\frac{E_{\mathrm{unit}}^{\mathrm{constr}} - \text{lead}}{h/N}$ & $\mathbb{CP}^d_N$ ($D$) & $C_{N, d}^{\mathrm{seq}}$ & $2(H_D - 1)$ \\
\midrule
$(256, 4)$ & $4$ & $+13.83$ & $+15.71$ & $\mathbb{CP}^2_3$ ($10$) & $1.3078$ & $3.8579$ \\
$(500, 5)$ & $5$ & $+14.99$ & $+16.38$ & $\mathbb{CP}^2_5$ ($21$) & $1.6188$ & $5.2907$ \\
$(1{,}009, 3)$ & $1$ & $+19.49$ & $+20.67$ & $\mathbb{CP}^3_2$ ($10$) & $1.1525$ & $3.8579$ \\
$(1{,}024, 4)$ & $4$ & $+16.96$ & $+17.66$ & $\mathbb{CP}^3_3$ ($20$) & $1.3177$ & $5.1955$ \\
\bottomrule
\end{tabular}
\end{table}

\appendix
\section{Proof of the Fourth-Moment Torus Kernel Bound}\label{app:kernel}

For completeness, we include the self-contained proof of Lemma~\ref{lem:c3-bubble}(2)~\eqref{eq:torus-kernel} for the $C^3$ degree-7 Hermite bubble $f_{a, r}$ at $\rho = 0.24$ and $R = 0.0317$ (following~\cite[Theorem~1.6, Step~3]{HelminenFuzzySphere2026}).

By translation invariance set $y = 0$, let $d := d_{\mathbb{T}^2}(x, 0) \in (0, 1/\sqrt{2}]$, and split at $d_{\max} := \alpha\rho = 0.144$ ($\alpha := 0.60$).

\medskip
\noindent\textbf{Case 1: $0 < d \le d_{\max}$.} Since $\sin^2\theta \ge \theta^2 - \frac{1}{3}\theta^4$ for all $\theta \in \mathbb{R}$, we have $q(x, 0) \ge 4\pi^2 d^2(1 - \frac{\pi^2}{3}d^2) \ge \frac{4\pi^2 d^2}{1 + \frac{2\pi^2}{3}d^2}$ (as $\frac{2\pi^2}{3}d_{\max}^2 < 1$), whence $\frac{1}{8\pi}g(q(x, 0)) \ge \frac{\pi d^2}{2(1 + K_{\mathrm{tor}} d^2)}$ with $K_{\mathrm{tor}} := \frac{8\pi^2}{3}$. Split $a \in [-\frac{1}{2}, \frac{1}{2}]^2$ into the core $\mathcal{C} := \{|a| \le \rho,\, |a - x| \le \rho\}$ and its complement $\mathcal{C}^c$. On $\mathcal{C}$, $s_{a, r}(x, 0) = \frac{r^2 d^2}{(r^2 + |a|^2)(r^2 + |a - x|^2)}$; extending $\mathcal{C} \subset \mathbb{R}^2$, applying Feynman parameterization $p^{-2} q^{-2} = 6\int_0^1 u(1 - u)((1 - u)p + uq)^{-4}\,du$ and polar integration in $a$, and integrating $\int_0^{R^2}\frac{s\,ds}{2(s + h)^3} = \frac{R^4}{4h(R^2 + h)^2}$ for $0 < u < 1$ ($h := u(1 - u) d^2 > 0$; the $d = 0$ case of~\eqref{eq:torus-kernel} is immediate) yields
\[
  I_{\mathrm{core}}(d)
  \;\le\; \frac{\pi d^2}{2}\int_0^1 \frac{du}{\bigl(1 + \frac{d^2}{R^2} u(1 - u)\bigr)^2}
  \;\le\; \frac{\pi d^2}{2}\,\frac{1}{1 + d^2/(4 R^2)}.
\]
On $\mathcal{C}^c$, $s_{a, r}(x, 0) \ne 0$ only inside $\mathcal{A} := (B(0, 2\rho) \cup B(x, 2\rho)) \setminus (B(0, \rho) \cap B(x, \rho)) \subset B(\frac{x}{2}, 2\rho + \frac{d}{2}) \setminus B(\frac{x}{2}, \rho - \frac{d}{2})$, of area $\le \pi(3\rho^2 + 3\rho d) \le (3 + 3\alpha)\pi\rho^2$. For every $a \in \mathcal{A}$, the segment $[a - x, a]$ stays in $\{|z| \ge (1 - \alpha)\rho\}$, where $\|Df_{0, r}\|_{\op} \le \frac{L_\alpha r}{\rho^2}$ with $L_\alpha = \max(\frac{2}{(1 - \alpha)^2}, 4) = 12.5$. Hence $s_{a, r}(x, 0)^2 \le \frac{L_\alpha^4 r^4 d^4}{16 \rho^8}$, and integrating $\int_0^R r^3\,dr = \frac{R^4}{4}$ yields $I_{\mathrm{rem}}(d) \le \frac{\pi d^4}{2}\cdot\frac{(3 + 3\alpha) L_\alpha^4 R^4}{32 \rho^6}$. Comparing $\frac{2}{\pi d^4}(\frac{\pi d^2}{2(1 + K_{\mathrm{tor}} d^2)} - I_{\mathrm{core}}(d))$ at $d = d_{\max}$ using $\pi < 3.1416$ gives
\[
  \frac{\frac{1}{4 R^2} - K_{\mathrm{tor}}}{(1 + K_{\mathrm{tor}} d_{\max}^2)(1 + d_{\max}^2/(4 R^2))}
  \;>\; 23.368 \;>\; 19.351 \;>\; \frac{(3 + 3\alpha) L_\alpha^4 R^4}{32 \rho^6},
\]
proving~\eqref{eq:torus-kernel} for all $0 < d \le d_{\max}$.

\medskip
\noindent\textbf{Case 2: $d \ge d_{\max}$.} By concavity of $s \mapsto \sin^2(\pi\sqrt{s})$ on $[0, \frac{1}{4}]$, $q(x, 0) \ge q_{\min} := 4\sin^2(\pi d_{\max})$. Partition $\mathbb{T}^2$ into $H_0 := \{a : d_{\mathbb{T}^2}(a, 0) \le d_{\mathbb{T}^2}(a, x)\}$ and $H_x := \mathbb{T}^2 \setminus H_0$. Using $\sigma_r(z) := \frac{1}{4}|f_{0, r}(z) - (0, 0, -1)|^2 \le \frac{r^2}{r^2 + |z|^2}$, the triangle inequality, and $(u + v)^4 \le (1 + \varepsilon)^3 u^4 + (1 + \varepsilon^{-1})^3 v^4$ ($\varepsilon := 0.40$) gives
\begin{align*}
  \iint_{\mathbb{T}^2} s_{a, r}(x, 0)^2\,da
  &\;\le\; 2(1 + \varepsilon)^3 \iint_{\mathbb{R}^2} \frac{r^4\,dz}{(r^2 + |z|^2)^2}
   + 2(1 + \varepsilon^{-1})^3 \iint_{|z| \ge d/2} \frac{r^4\,dz}{(r^2 + |z|^2)^2} \\
  &\;\le\; 2\pi(1 + \varepsilon)^3 r^2 + \frac{8\pi(1 + \varepsilon^{-1})^3 r^4}{d^2}.
\end{align*}
Integrating $\frac{dr}{r}$ over $(0, R]$ yields $I_R(x, 0) \le (1 + \varepsilon)^3\pi R^2 + (1 + \varepsilon^{-1})^3\frac{2\pi R^4}{d_{\max}^2}$. With $3.14159 < \pi < 3.1416$, $\sin(0.144\pi) > 0.4369$ gives $q_{\min} > 0.763526$ and
\[
  I_R(x, 0) \;<\; 0.021782 \;<\; 0.021986 \;<\; \frac{1}{8\pi}\,g(q_{\min}) \;\le\; \frac{1}{8\pi}\,g\bigl(q(x, 0)\bigr),
\]
completing the proof of~\eqref{eq:torus-kernel} for all $x, y \in \mathbb{T}^2$. \qed

\end{document}